\documentclass[11pt,reqno]{amsart}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.1in,textheight=8.96in,headheight=15pt,headsep=18pt,footskip=27pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Perfect powers and products of long arithmetic progressions},
  pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PP}{\mathcal P}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\LL}{\mathcal L}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\begin{document}
\title[Perfect powers and long progressions]{Perfect powers and products of long\\ arithmetic progressions}
\author{Mingchang Liu}
\date{}
\begin{abstract}
For coprime positive integers $n,d$, the product of the $k$ terms
$n,n+d,\ldots,n+(k-1)d$ is never a perfect power when
$\log k\ge200\,000$. We also classify the solutions with nonzero
terms of either sign. For positive terms we then count positions
where primes above $k$ obstruct every exponent on a prescribed
nonempty list of boundedly many primes. For sufficiently large
$k$ the minimum over $d\ge2$ is $\pi(2k)-\pi(k)$.
Over $d\ge3$ it is asymptotic to $5k/(4\log k)$. To leave a
perfect power without a smooth multiplier, one must delete
at least $(4/3-o(1))k/\log k$ terms when $d\ge2$.
\end{abstract}
\maketitle

\section{Introduction}

In a progression of $k$ positive integers with coprime first
term and common difference, a prime larger than $k$ can divide
only one term. If its multiplicity there is odd, for instance,
we must delete that term to leave a square. How many terms must
we delete? Can we find positions that must be deleted for several
different exponents at once?

Erd\H os conjectured that no perfect power occurs at any length
$k\ge4$ when the first term and common difference are positive
and coprime~\cite[Problem~672]{EP}. See also the short formulation
in~\cite[Problem~1.32]{Va99}.
Bennett and Siksek~\cite[p.~356]{BS} state the conjecture for all
sufficiently large $k$. We prove this version with a numerical cutoff.

\begin{theorem}\label{th:main}
Let $n,d$ be coprime positive integers and let $\log k\ge200\,000$.
Then
\[
                   \prod_{i=0}^{k-1}(n+id)\ne y^\ell
\]
for every pair of integers $y,\ell$ with $\ell\ge2$.
\end{theorem}

Xu~\cite[Theorem~1.1]{Xu} also proves the exclusion for sufficiently
large $k$, with an effectively computable threshold. His classification
when both signs are allowed agrees with Theorem~\ref{th:signed}
below, including its consequence for rational points. Here we give
the same numerical cutoff for the positive and signed problems. We
then study how many positions obstruct several exponents at once
and which progressions minimize that number.

All logarithms are natural. For $d=1$ the theorem of Erd\H os and
Selfridge~\cite{ES} applies already at length two. For arbitrary $d$, the results
of Bennett, Bruin, Gy\H ory and Hajdu~\cite{BBGH} and their
predecessors covered $4\le k\le11$. Gy\H ory, Hajdu and
Pint\'er~\cite{GHP} extended this to $4\le k\le34$.
The remaining range of lengths is finite but very large, with
$n,d$ unbounded at each length.

Bennett and
Siksek~\cite[Theorem~2]{BS} showed that for each sufficiently large
$k$ a prime exponent in a solution is at most $\exp(10^k)$.
In the other direction, Pratt~\cite[Theorem~1.2]{Pratt} excluded
$2\le\ell\le(\log\log k)^{1/5}$ for large $k$, and
Xie~\cite[Theorem~1]{Xie} excluded prime exponents $p\le ck$ for
an absolute $c>0$ and $d>1$.

Suppose the product is a $p$-th power for a large prime $p$.
We use the reductions of many Frey curves at once to find a
rational number $C/D$ such that all but a bounded number of
primes $q\le k$ with $q\nmid d$ divide $Dn+Cd$.
This divisibility lets us choose three terms that become distinct
$p$-th powers in arithmetic progression after we remove all prime
factors up to $k$, with multiplicity. Section~\ref{sec:idea} explains
the choice.

Both here and in Xu~\cite[Lemma~2.2 and Propositions~3.3 and~4.1]{Xu},
groups of six terms give rise to Frey curves. Their reductions
constrain pairs of integers modulo many primes. Both arguments
use an auxiliary polynomial to detect lines and then control
their intercepts and slopes. Xu applies the larger sieve twice.
Here we give explicit bounds for the height of the intercept and
the product of the exceptional primes, and sieve the spacing of
three denominators in arithmetic progression. Both arguments
finish with the theorem of Darmon and Merel. For small exponents
we bound the rank by descent and apply the quantitative Mordell
bound of Yu, Yuan and Zhou~\cite[Theorem~1.3]{YYZ}.

\subsection{Deletions and large prime divisors}
Unless stated otherwise, $n$ and $d$ are positive coprime integers.
Write
\[
 T_i=n+id\quad(0\le i<k),\qquad M=T_{k-1},\qquad L=\log k.
\]
As $(T_i,d)=1$, a common divisor of $T_i$ and $T_j$ divides $i-j$.
Thus a prime $q>k$ divides at most one term. If $p\nmid v_q(T_i)$
for some such prime, we say that $T_i$ \emph{obstructs} a $p$-th
power. Every subproduct containing $T_i$ has the same obstruction.

For a nonempty set $\PP$ of prime exponents let $b_{\PP}$ be the
number of terms obstructing every $p\in\PP$. The witnessing prime $q$
may depend on $p$. Write $T_i=a_iR_i$ with $a_i$ the largest divisor
of $T_i$ supported on primes at most $k$. We call $a_i$ the small part
and $R_i$ the rough part. Thus $b_{\PP}$ counts the indices $i$
for which $R_i$ is not a $p$-th power for any $p\in\PP$.

For a single $p$, $b_{\{p\}}$ is exactly the least number of
deletions needed to leave a product $by^p$ with $b$ $k$-smooth,
meaning that no prime above $k$ divides $b$. Indeed, after deleting
the obstructing terms, take $b$ to be the product of the remaining
small parts. If one insists on $b=1$, further deletions may be
necessary.

\begin{theorem}\label{th:unrestricted}
Suppose $L\ge200\,000$ and $M\ge 1.8k$. For every prime $p$,
\[
        b_{\{p\}}>B_k,\qquad
        B_k=\min\big\{k/(5L),\,k\exp(-147\,000)\big\}.
\]
\end{theorem}

Write $\omega_{>t}(b)$ for the number of distinct primes above
$t$ dividing $b$.

\begin{corollary}\label{th:delete}
Suppose $L\ge200\,000$. If deleting the indices in $I$ leaves a product
$by^\ell$ with $b,y$ positive integers and $\ell\ge2$, then
\[
 |I|+\omega_{>k/2}(b)>B_k .
\]
For $M\ge1.8k$ one can replace $k/2$ by $k$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{th:delete} and Theorem~\ref{th:main}]
Take a prime $p\mid\ell$. When $M\ge1.8k$ each surviving obstruction
requires a different prime above $k$ in $b$. If $M<1.8k$, then
$d=1$ and $n=M-k+1<M/2$. Every prime in $(M/2,M]$ occurs as a
term and divides no other term. There are more than $0.49 k/L$
such primes by \cite[(3.1)--(3.2)]{RS}, since $k\le M<1.8k$.
Each requires a deletion or a prime divisor of $b$.
With $I=\varnothing$ and $b=1$, Corollary~\ref{th:delete}
implies Theorem~\ref{th:main}.
\end{proof}

When $d=2$, terms of opposite signs can pair off, sometimes
leaving one unmatched square.

\begin{theorem}\label{th:signed}
Let $L\ge200\,000$, $n\in\mathbb Z$, $d\ge1$, $(n,d)=1$, and
suppose no $T_i$ vanishes. Then $\prod_i T_i$ is an $\ell$-th
power of an integer, $\ell\ge2$, if and only if $\ell=d=2$ and
\[
 (4\mid k\ \text{and}\ n=1-k)
   \quad\text{or}\quad
 (k\text{ is an odd square and }n=2-k).
\]
Consequently the affine rational points on
$y^\ell=\prod_{i=0}^{k-1}(x+i)$ are $(-i,0)$ for $0\le i<k$,
together with
\[
 \left(-\frac{k-1}2,\ \pm\frac{(k-1)!!}{2^{k/2}}\right)
                     \quad\text{if }4\mid k,\quad\ell=2,
\]
where $(k-1)!!$ is the product of the positive odd integers below $k$.
\end{theorem}

Theorem~\ref{th:signed} proves Conjecture~1.1 of Pratt~\cite{Pratt}
for large $k$. In Section~\ref{sec:signed}, Proposition~\ref{prop:smooth}
proves his Conjecture~1.3
in the same range, allowing a $k$-smooth multiplier.
The same list of starting terms and differences appears
in Xu~\cite[(5.6)]{Xu}.
At small lengths there are other solutions. For example,
F\"uhrer observed that $(-6)(-1)\cdot4\cdot9=6^3$~\cite{EP}.
Pratt's conjecture includes this example and its reflection.

The rational points in Theorem~\ref{th:signed} are those predicted
for large $k$ by Sander's conjecture~\cite{Sander} in the form
given by Bennett and Siksek~\cite[p.~2250]{BSr}, with the parity
correction in Pratt~\cite[arXiv version, Conjecture~A and the following remark]{PrattR}.
For prime $\ell$ coprime to $k$, Pratt~\cite[arXiv version, Theorem~1.1]{PrattR}
proved the assertion for $5\le\ell\le(\log\log k)^{1/5}$.
His later theorem~\cite[Theorem~1.2]{Pratt} covers all integers
$2\le\ell\le(\log\log k)^{1/5}$. Xie~\cite[Corollary~5]{Xie}
allows any $\ell$ with a prime divisor at most $c_1k$, for an
absolute $c_1>0$. For upper bounds on a possible prime exponent
see also Das and Pratt~\cite[Theorem~1.3]{DP}.

\subsection{Several exponents at once}
Theorem~\ref{th:unrestricted} gives a set of indices for each prime
exponent separately. Different exponents could in principle give
disjoint sets. The next theorem counts their intersection. Put
$T=\log L$.

\begin{theorem}\label{th:lists}
Suppose $M\ge k^2$.
\begin{enumerate}
\item[(a)] For each fixed $r\ge1$ there is a $c_r>0$ such that
for all sufficiently large $k$ and $1\le|\PP|\le r$,
\[
                         b_{\PP}\ge c_r kT/L .
\]
\item[(b)] Fix $0<\delta<1$. For some $c_\delta>0$ and all
sufficiently large $k$,
\[
  1\le|\PP|\le \exp\big(c_\delta(\log T)^{1/9}\big)
           \quad\Longrightarrow\quad b_{\PP}>kT^{1-\delta}/L .
\]
\end{enumerate}
Both assertions are uniform in $n,d$ and in the primes on the list.
\end{theorem}

For one prime $p\le k^\alpha$ with fixed $0<\alpha<1$, part (a)
follows from Xie~\cite[Theorem~3]{Xie}. The point here is that
the primes may be arbitrarily large and the same indices work
for all of them.

When $d$ is polynomially bounded we obtain a positive proportion
and allow longer lists by an elementary argument. Put $\eta=10^{-6}$.

\begin{theorem}[Common obstructions]\label{th:pairs}
Fix $D>0$. For all sufficiently large $k$, if $d\le k^D$ and $M\ge k^2$,
then for every nonempty list $\PP$ of at most $k^\eta$ distinct primes,
\[
                         b_{\PP}>\eta k/4.
\]
There is no upper bound on $n$ or on the primes in $\PP$.
\end{theorem}

The proof needs only the condition \eqref{kernel} below in place
of $d\le k^D$. For instance, if $d$ is prime and every $p\in\PP$
is at most $\sqrt k$, there is no size restriction on $d$.

For $d=1$, $b_{\{2\}}$ is the function $g(n,k)$ of Mukhopadhyay and
Shorey~\cite[pp.~79, 83--84]{MS}. For $n>k^2$ they record the bounds
$g\gg k/L$ of Erd\H os and $g\gg k\log L/L$ of Shorey.
Theorem~\ref{th:pairs} gives $g>\eta k/4$ for $n\ge k^2-k+1$.

Let $s_1$ count the indices $i$ for which some prime $q>k$ satisfies
$v_q(T_i)=1$. Then $s_1\le b_{\PP}$ for every $\PP$. The converse
fails even for the list $\{2,3\}$, as the rough part $q^2r^3$
with distinct primes $q,r>k$ shows.

\begin{corollary}\label{cor:one}
Fix $A>0$. For all sufficiently large $k$, if $k^2\le M\le A k^5$,
then $s_1>\eta k/8$.
\end{corollary}

The distinction disappears below $k^2$. Here a rough part is either
$1$ or a prime, so $b_{\PP}=s_1$. Combining the two height ranges
gives a sharp result. For example, among all $n,d$ with $d\ge2$
the minimum of $b_{\PP}$ is exactly $\pi(2k)-\pi(k)$ for every
list in Theorem~\ref{th:lists} and all sufficiently large $k$.
Theorem~\ref{th:race} in Section~\ref{sec:extrema} describes every
case of equality and the change in the minimum when $d=2$ is excluded.
These minima count obstructions from primes above $k$. For a
perfect power with no multiplier, primes below $k$ force a stronger
deletion bound, as we show at the end of Section~\ref{sec:extrema}.

\subsection{Earlier work on deletions and prime divisors}
Pratt~\cite[Theorems~1.4 and~1.5]{Pratt} allows arbitrary $d$ for
$2\le e\le(\log\log k)^{1/5}$. For large $k$, if deleting at most
$0.2k/\log k$ terms leaves a product $by^e$ with $b$ $k$-smooth,
the remaining product is itself $k$-smooth.
Xie~\cite[Corollary~6]{Xie} also treats signed
progressions with nonzero terms. Suppose $d\ge3$ and $e$ has a prime
divisor at most $c_{\rm del}k$, for an absolute $c_{\rm del}>0$.
For fixed $0<\delta<1/2$ and large $k$, deleting at most
$\delta k/\log k$ terms cannot leave a product $by^e$ with every
prime divisor of $b$ at most $k$. Xie shows that the constant
$1/2$ is sharp for this assertion with a multiplier.

Xu~\cite[Theorem~1.2]{Xu} allows any exponent and either sign.
For fixed $A>0$ and sufficiently large $k$, if at most $Ak/\log k$
omissions leave a nonzero power times a $k$-smooth integer, every
retained term is $k$-smooth and the maximum absolute term of the
original progression is $O_A(k)$. In particular, for positive terms
with $M/k\to\infty$, deleting the obstructions to a single prime
exponent shows that $b_{\{p\}}/(k/\log k)\to\infty$ uniformly in $p$.
For signed progressions with $d\ge3$, Xu obtains an asymptotic
minimum of $k/(2\log k)$ omissions with a smooth multiplier~\cite[\S5]{Xu}.
Our minima concern positive progressions. For several exponents
we count the intersection of the sets of obstructing positions.

Shorey and Tijdeman~\cite{ST,ST2} related perfect powers to prime
factors of the common difference. For $d\ge2$ and large $k$,
Laishram and Shorey~\cite[Theorem~1]{LS04} (see also
\cite[Lemma~6]{LS} for $d>2$) already give the sharp lower bound
$\pi(2k)-\pi(k)$ for the number of terms with a prime factor above
$k$. This gives the bound for $b_{\PP}$ below $k^2$. At greater
heights a term counted by their statistic may have a rough part
which is a power.

For $d=1$, Venkat~\cite[Theorem~3.1]{Venkat} proves that
$\gg_{\delta,A} k$ primes above $k$ have valuation one whenever
$k^{1+\delta}\le M\le k^A$, for fixed $A\ge1+\delta>1$.
Each term has at most $A$ such divisors, so this gives
$s_1\gg_{\delta,A} k$. Corollary~\ref{cor:one} allows arbitrary
differences in the narrower height range stated there.

Pineda Montoya~\cite[Theorem~5.7 and Corollary~5.8]{PM} proves a
stronger density estimate, even when only a proportion $4/9$ of
the terms is retained, for
$k^2\le M\le k^{3-\delta}$ with fixed $\delta>0$, and under $abc$
for all $M\ge k^2$. Corollary~\ref{cor:one} reaches $Ak^5$
unconditionally. His bounded-multiplicity results
\cite[Theorems~1.1--1.2]{PM} use a separate height hypothesis.
Venkat also studies the minimum number of primes of valuation one,
including primes at most $k$, using results of Granville~\cite{Gbin}
under $abc$. His unconditional minimum theorem for $d=1$ reaches
$M\le\exp(cL^{3/2}/\sqrt T)$.
For $k^5\le M\le\exp(c_\beta L^2/T)$ and $0<\beta\le1/4$,
his Proposition~3.2 counts primes of valuation one in
$(k,k+k^{1-\beta}]$. In Appendix~\ref{app:short} we count such
primes just \emph{below} $k$ for arbitrary $d$ and
$k^2\le M\le\exp(cL^{3/2}/\sqrt T)$.

Shorey and Tijdeman~\cite[pp.~394--395]{ST3} grouped terms with a
common divisor of their squarefree parts. For the grouping argument
used here, see Pratt~\cite[Lemma~4.4 and the proof of
Proposition~3.5]{Pratt} and Xie~\cite[p.~8]{Xie}. Pratt traces the
underlying combinatorial lemma to Erd\H os~\cite[Lemma~1]{E39}.

\subsection{How the three powers arise}\label{sec:idea}
Suppose that $R_i=X_i^p$ at all but a few indices. For each prime
up to $k$, remove a term of maximal valuation. The remaining small
parts have product dividing $(k-1)!$. Their sizes are therefore
constrained. In Section~\ref{sec:groups} we group indices by a
common divisor $f$ of their small parts. Since $f$ also divides
their differences, we obtain many systems
\[
               T_{i+fh_j}=fb_j X_{i+fh_j}^p
\]
with the same small coefficients $b_j$ and gaps $h_j$. Each
repetition gives a different rational point on a single curve.
Section~\ref{sec:cyclic} bounds the rank of its Jacobian by descent.
The quantitative Mordell bound of Yu, Yuan and Zhou~\cite{YYZ}
then forces $p>k^{1/50}$.

For these large exponents, the Frey curves attached to triples
give a different constraint. We find one set of pairs $(f,i)$
which, modulo each of many primes $q$, lie on few lines through
$(0,-n/d)$. The lines can vary with $q$, but the pairs do not.
A determinant argument puts most of these pairs on lines over
$\mathbb Q$. We show that these lines share a rational intercept
$C/D$, with $D$ bounded. In particular $M_0=Dn+Cd$ is nonzero
and divisible by every prime $e^{1000}<q\le k$ with $q\nmid dp$,
with at most five exceptions (Section~\ref{sec:exceptional}).

Why should an intercept produce three powers? Choose integers
$u_0,u_1,u_2$ in arithmetic progression and set $U=u_0u_1u_2$.
If $Di_j-C=zU/u_j$, then
\[
     \frac{DT_{i_j}}{U/u_j}
       =\frac{M_0+d(Di_j-C)}{U/u_j}
       =dz+\frac{M_0}{U}u_j .
\]
The right side is affine in $u_j$. We therefore want the small
parts $a_{i_j}$ to be proportional to $U/u_j$. The prime divisors
of $M_0$ give precisely the divisibility we need. Two sieves,
first on the denominators and then on $z$, fix the valuations
and avoid the exceptional indices. Dividing out the small parts
leaves a nonconstant progression of three $p$-th powers, contrary
to Darmon and Merel~\cite{DM}.

Figure~\ref{fig:proof} shows where the interval sieve enters this
argument.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
 stagebox/.style={draw=black!65,rounded corners=1.3pt,align=flush center,
   inner xsep=5pt,inner ysep=4pt,text width=103mm,font=\small},
 arr/.style={-{Stealth[length=1.8mm]},semithick},
 usesieve/.style={-{Stealth[length=1.6mm]},densely dashed}]
\node[stagebox] (small) {
  \textbf{Six-term groups}\quad \S\S\ref{sec:groups}--\ref{sec:cyclic}\\[2pt]
  Repeated coefficients give more points on a cyclic cover\\
  than the Mordell bound permits for $p\le k^{1/50}$.};
\node[stagebox,below=4mm of small] (frey) {
  \textbf{Frey curves}\quad \S\S\ref{sec:frey}--\ref{sec:cost}\\[2pt]
  One class of triples gives at least $ke^{-198}$ pairs $(f,i)$.\\
  The same pairs lie on few lines modulo each admissible $q$.};
\node[stagebox,below=4mm of frey] (intc) {
  \textbf{The common intercept}\quad \S\ref{sec:plane}\\[2pt]
  Lines over $\mathbb Q$ carrying many pairs meet at $(0,C/D)$.\\
  Almost all primes up to $k$ coprime to $dp$ divide $M_0=Dn+Cd$.};
\node[stagebox,below=4mm of intc] (den) {
  \textbf{Three denominators}\quad \S\ref{denominatorsec}\\[2pt]
  Choose $u_0,u_1,u_2$ in arithmetic progression\\
  with $U=u_0u_1u_2$ squarefree and $U\mid M_0$.};
\node[stagebox,below=4mm of den] (inv) {
  \textbf{Inversion}\quad \S\ref{sec:inversion}\\[2pt]
  Choose $z$ so that $Di_j-C=zU/u_j$ and $a_{i_j}\propto U/u_j$.\\
  The three rough parts are distinct $p$-th powers in progression.};
\node[draw=black!65,rounded corners=1.3pt,densely dashed,
  inner sep=4pt,right=8mm of intc,align=flush center,font=\small] (sieve)
  {Interval sieve\\Lemma~\ref{sieve}};
\draw[arr] (small) -- (frey);
\draw[arr] (frey) -- (intc);
\draw[arr] (intc) -- (den);
\draw[arr] (den) -- (inv);
\draw[usesieve] (sieve.north) |- (frey.east);
\draw[usesieve] (sieve.south) |- (inv.east);
\draw[usesieve] (sieve.south |- den.east) -- (den.east);
\end{tikzpicture}
\caption{Proof of Theorem~\ref{th:unrestricted} by contradiction.
Assume $b_{\{p\}}\le B_k$. The dashed arrows mark the three stages
that use the interval sieve. The last step contradicts the theorem of
Darmon and Merel.}\label{fig:proof}
\end{figure}

Section~\ref{sec:signed} treats signs. For a list of exponents we
use longer progressions in the last step (Section~\ref{sec:lists}).
The elementary proof in Section~\ref{sec:pairs} uses pairs in place
of triples and is independent of the results on curves.
Sections~\ref{sec:extrema}--\ref{sec:excess} determine the minima
and describe near equality. Appendix~\ref{app:exc} supplies the
estimate for an exceptional character.

\section{Extracting a common pattern}\label{sec:groups}

We begin the proof of Theorem~\ref{th:unrestricted}. Suppose that
$L=\log k\ge200000$, $M\ge1.8k$ and that for some prime $p$ the set
\[
 \mathcal E=\{i:\ p\nmid v_q(T_i)\text{ for some prime }q>k\}
\]
has at most $B_k$ elements. We first show that $M\ge k^2$. We then
find many short systems of equations in $p$-th powers with the same
coefficients. The number of solutions of one such system will force
$p$ to be large.

\subsection{The factorial estimate}
We record some prime estimates used throughout the proof. For $x\ge2$
and $2\le y<z$,
\begin{align}
 \pi(x)&\le1.26x/\log x,\quad
 \vartheta(x)=\sum_{q\le x}\log q\le2x,\quad
 \left|\sum_{q\le x}\frac{\log q}{q}-\log x\right|\le6,
 \label{prime}\\
 \left|\sum_{y<q\le z}\frac1q-\log\frac{\log z}{\log y}\right|
 &\le\frac{12}{\log y},\qquad
 \sum_{q\le x}\frac1q\le \log(1+\log x)+1+\frac{6}{\log x}.
 \label{rec}
\end{align}
Here $q$ runs over primes. The first two bounds follow from
Rosser and Schoenfeld~\cite[(3.6)]{RS} and
$\vartheta(x)\le\pi(x)\log x$. For the third, the contribution
of the first powers of the primes to $\log(\lfloor x\rfloor!)$ lies
between $x\sum_{q\le x}(\log q)/q-\vartheta(x)$ and
$x\sum_{q\le x}(\log q)/q$. Higher powers contribute at most
$x\sum_{a\ge2}(\log a)/(a(a-1))<3x$ by integral comparison.
Use $x\log x-2x\le\log(\lfloor x\rfloor!)\le x\log x$.
Partial summation gives the interval estimate in \eqref{rec}.
For the last bound compare the sum with $\log\zeta(1+1/\log x)$,
using $1-e^{-t}\le t$ for $t\ge0$ and $\zeta(1+u)\le1+1/u$ for $u>0$.

Let $a_i$ be the largest divisor of $T_i$ supported on primes at most $k$.
For $i\notin\mathcal E$ write $T_i=a_iX_i^p$. The positive integers
$X_i$ have all their prime factors above $k$ and are pairwise coprime,
since $\gcd(T_i,T_j)\mid i-j$ for distinct indices.
For each prime $q\le k$ dividing the product choose, among all indices,
an index $j_q$ maximizing $v_q(T_{j_q})$. Remove the chosen indices and
$\mathcal E$ to obtain $I_0$. Then
\begin{equation}\label{fact}
 |I_0|\ge k-1.261k/L,\qquad
 \prod_{i\in I_0}a_i\ \bigg|\ (k-1)!
          \prod_{\substack{q\le k\\q\mid d}}q^{-v_q((k-1)!)} .
\end{equation}
Indeed $|\mathcal E|\le k/(5L)$ and $\pi(k)<1.001k/L$
by~\cite[(3.2)]{RS}. Each selected $q$ is coprime to $d$, so
$v_q(T_i)\le v_q(i-j_q)$ for $i\in I_0$.
Now $j_q!(k-1-j_q)!$ divides $(k-1)!$.

If $M<k^2$, every $X_i$ on $I_0$ equals one. Writing $m=|I_0|$,
the surviving product dominates both $n^m$ and $d^{m-1}(m-1)!$.
By \eqref{fact}, $\log((k-1)!)\le kL-k+1$ and
$(k-1)!/(m-1)!\le k^{k-m}$, we obtain
\[
 \log(n/k)\le\frac{0.261+1/k}{1-1.261/L}<\log1.31,\quad
 \log d\le\frac{1.261}{1-1.261/L-1/k}<\log4 .
\]
For $d=3$ the missing $3$-part in \eqref{fact} decreases the last
numerator by at least $(1/3-2/k)\log3$, giving $\log d<\log3$.
For $d=1,2$ every prime in $(1.31k,1.8k]$ occurs as a term, since
$n<1.31k$, $M\ge1.8k$ and $n$ is odd if $d=2$. Each such term
belongs to $\mathcal E$. But for $k/2\le x\le1.8k$,
Rosser and Schoenfeld~\cite[(3.1)--(3.2)]{RS} give
\[
  x/\log x<\pi(x)<(1+1.5/\log x)x/\log x .
\]
Hence $\pi(1.8k)-\pi(1.31k)>0.4k/L$, a contradiction.
We have proved $M\ge k^2$.

\subsection{Grouping by a divisor}
A divisor of two small parts also divides the difference of the
indices. Dividing by it controls both the coefficients and the gaps
in the resulting equations. We use a weighted version of the grouping
argument in Pratt~\cite[Lemma~4.4]{Pratt}.

\begin{lemma}\label{groups}
Let $H=L^5$. There are at least $k/(100L)$ pairwise disjoint
groups of six indices in $I_0$ of the form
\[
 i_j=i+fh_j,\quad a_{i_j}=fb_j,\quad X_{i_j}>1,\qquad
 0=h_0<\cdots<h_5\le H,\quad 1\le b_j\le H,\quad 1\le f<k .
\]
\end{lemma}
\begin{proof}
Remove $0,1,2,3$ from $I_0$ for this construction. Give each
remaining index weight $\log^+(3k/a_i)$, where
$\log^+x=\max(0,\log x)$. By \eqref{fact} the total weight is at least
\[
 (k-1.261k/L-4)(L+\log3)-kL+k-1>0.835k .
\]
Use only indices of positive weight. They satisfy $X_i>1$ because
$T_i\ge iM/(k-1)>3k$.

Put $U=L^{19/4}$, so $3U\le H$. When $a_i=a\le k/U$, take $f=a$.
In each interval $[ua\lfloor U\rfloor,(u+1)a\lfloor U\rfloor)$,
$u\ge0$ integral, form as many disjoint groups with this $a$ as
possible. The indices in a group are congruent modulo $a$. At most
five indices per interval are unused, with total lost weight at most
\[
 5(L+2)\sum_{a\le k/U}\left(1+\frac{2k}{aU}\right)
 \le\frac{5k(L+2)(3+2L)}U<0.01k .
\]
For $a_i>k/U$, take the least divisor $f$ of $a_i$ exceeding $k/U$
and group by $f$. This gives $a_i/f<3U$ and $(i_5-i_0)/f<U$.
For $f\le k/200$ the lost weight is at most
\[
 5\sum_{f\le k/200}\log(3k/f)
 \le 5(k/200)(1+\log600)<0.19k .
\]
If $f>k/200$, each prime divisor of $f$ exceeds $U/200>e^{50}$,
since otherwise we could divide it out and still exceed $k/U$.

Put $V=e^{50}$. The number of integers up to $x$ with no prime factor
at most $V$ is at most $0.021x+V^{61}$. Indeed, truncating
inclusion--exclusion at even order $60$ gives an upper bound, with
main coefficient at most
\[
 \prod_{q\le V}(1-1/q)+\frac{(\sum_{q\le V}1/q)^{61}}{61!}
 \le 1/\log V+6^{61}/61!<0.021 .
\]
Here the first inequality uses the next truncation as a lower bound,
and the second uses the harmonic sum and \eqref{rec}. The rounding
errors have modulus at most one each, with distinct products at most
$V^{60}$. Summing $5\log(3k/f)$ over these possible $f\le3k$ by
partial summation bounds the remaining loss by
\[
 5\big(0.021\cdot3k+V^{61}\log(3k)\big)<0.32k .
\]
Thus the retained weight exceeds $0.31k$, and each group carries
at most $6(L+2)$. In any completed group $f$ divides a nonzero
difference of indices, so $f<k$.
\end{proof}

\section{Counting points on cyclic covers}\label{sec:cyclic}

A group from Lemma~\ref{groups} gives a system in which the common
divisor $f$ has disappeared. We bound the number of solutions for
one fixed choice of coefficients and gaps. For $p\ge5$ it suffices
to use the first three terms, as in Xie~\cite[Lemma~1]{Xie}.
For $p=2,3$ we keep six terms to obtain a curve of genus at least two.
Pratt~\cite[Remark~4.3]{Pratt} suggested combining descent on such
curves with the quantitative Mordell bound of Yu, Yuan and Zhou.
We need the dependence on both the exponent and the coefficients.

\begin{lemma}\label{lem:pattern-points}
Let $L=\log k\ge200000$ and $H=L^5$. Fix a positive integer $d$, a
prime $p\le k^{0.02}$ and integers
$0=h_0<h_1<\cdots<h_5\le H$, $1\le b_j\le H$. Fewer than $k^{3/5}$
tuples of positive integers $(x_0,\ldots,x_5)$ satisfy
\begin{equation}\label{cyclic-system}
 b_j x_j^p=b_0x_0^p+h_jd\quad(1\le j\le5),\qquad
 \gcd(x_0,x_1)=1 .
\end{equation}
For $p\ge5$ the same bound holds for triples using only $j=1,2$.
\end{lemma}

\begin{proof}
We map the tuples injectively to rational points of a curve
$\mathcal C$. Write $J$ for its Jacobian, $g$ for its genus and
$r$ for the rank of $J(\mathbb Q)$. The quantitative Mordell bound
of Yu, Yuan and Zhou~\cite[Theorem~1.3]{YYZ} gives, for a smooth
projective geometrically connected curve over $\mathbb Q$ of genus
$g\ge2$,
\begin{equation}\label{yyz-bound}
 \#\mathcal C(\mathbb Q)\le 10^{13}g^8
 \min\left\{1+\frac{5}{4\sqrt g},\,1+\frac{3\log g}{g}\right\}^{r}.
\end{equation}
We use the second bound. Its base tends to one fast enough to
offset the growth of the rank with $p$.

\paragraph{The curves.}
For $p=2,3$ take the smooth projective model of
\[
 u^p=\frac{\prod_{j=0}^5(t+h_j)}{\prod_{j=0}^5b_j},
 \qquad
 t=\frac{b_0x_0^p}{d},\qquad u=\frac{\prod_{j=0}^5x_j}{d^{6/p}} .
\]
The coordinate $t$ determines $x_0$, hence the entire tuple.
For $p\ge5$ put
\[
 A_0=(h_2-h_1)b_0,\quad A_1=h_2b_1,\quad A_2=h_1b_2,\quad W=A_0A_1A_2 .
\]
Eliminating $d$ gives $A_0x_0^p+A_2x_2^p=A_1x_1^p$. Take the smooth
projective model of
\[
 u^p=\frac{A_1^2}{A_0A_2}t(1-t),
 \qquad t=\frac{A_0x_0^p}{A_1x_1^p},\qquad u=\frac{x_0x_2}{x_1^2} .
\]
Here $t$ determines the positive reduced fraction $x_0/x_1$, and
\eqref{cyclic-system} determines the other coordinates.

The simple finite zeros give geometric irreducibility. The degree
$p$ map to the $t$-line has $s=6$ branch points for $p=2,3$ and
$s=3$ otherwise. Indeed, the pole at infinity has order $6$ in the
first equation and $2$ in the second, so only the second cover
ramifies there. Each branch point is rational and totally ramified.
Riemann--Hurwitz gives $g=(s-2)(p-1)/2\ge2$.

\paragraph{Descent.}
We give the rank estimate with constants, following the cyclic
descent of Poonen and Schaefer~\cite[Section~6 and Lemma~13.4]{PS}
and the three-point calculation of Xie~\cite[Lemma~1]{Xie}.
Let $F=\mathbb Q(\zeta_p)$ and let $\tau$ denote the automorphism
of $J_F$ induced by $u\mapsto\zeta_p u$. Pushforward to the
quotient line followed by pullback gives
$1+\tau+\cdots+\tau^{p-1}=0$ on $J$. Thus $\mathbb Z[\zeta_p]$
acts on $J_F$. The endomorphism $\lambda=1-\tau$ is an isogeny of
degree $p^{s-2}$, since $\lambda^{p-1}$ is multiplication by $p$
up to a cyclotomic unit.

Write $P_1,\ldots,P_s$ for the ramification points. The classes
$P_j-P_{s-1}$ with $1\le j\le s-2$ lie in $J[\lambda]$.
Their multiples by $p$ are pullbacks of principal divisors on the
line. If a combination
is principal, the defining function is an eigenfunction for the
covering group since its divisor is invariant. It has the form
$f(t)u^a$, $0\le a<p$, over an algebraic closure. Its order at
$P_s$ is zero. As $\operatorname{ord}_{P_s}u$ is prime to $p$ and
the order of $f(t)$ is divisible by $p$, we get $a=0$. All
coefficients of the combination are then divisible by $p$.
By the degree calculation these rational classes generate the full
kernel, so $J[\lambda]\simeq\mu_p^{s-2}$ over $F$.

The space $V=J(F)\otimes_{\mathbb Z}\mathbb Q$ is a vector space over
$F$ via $\tau$. The Galois action is semilinear since
$\sigma(\zeta_p)=\zeta_p^a$ implies $\sigma\tau\sigma^{-1}=\tau^a$.
Averaging identifies the invariant subspace with
$J(\mathbb Q)\otimes_{\mathbb Z}\mathbb Q$. Writing
$G=\operatorname{Gal}(F/\mathbb Q)$, semilinear descent gives
$F\otimes_{\mathbb Q}V^G\simeq V$. Hence $\dim_F V=r$, with
no factor $p-1$. The torsion-free quotient of
$J(F)$ localized at $(1-\zeta_p)$ is free of rank $r$ over the local
discrete valuation ring, whose residue field is $\mathbb F_p$.
Its reduction modulo $\lambda$ is a quotient of
$J(F)/\lambda J(F)$, so
\[
r\le\dim_{\mathbb F_p}\big(J(F)/\lambda J(F)\big).
\]

Let $S$ be the set of finite places of $F$ over primes dividing
\[
 \begin{cases}
 6\prod_{j=0}^{5}b_j\prod_{0\le i<j\le5}(h_j-h_i), & p=2,3,\\
 2pW,&p\ge5.
 \end{cases}
\]
The covers have good reduction outside $S$. For the first cover
the six roots remain distinct and in the chart $(1/t,u/t^{6/p})$
the right side is a unit at infinity. For the second write
$y=2t-1$ and $c=4A_0A_2/A_1^2$, so $y^2=1-cu^p$. The finite
roots remain simple and the chart $z=1/u$, $v=yz^{(p+1)/2}$
has equation $v^2=z^{p+1}-cz$, smooth at $z=0$.

At these places $\lambda$ extends to a finite \'etale isogeny of
the Jacobian, since it divides multiplication by $p$ and $p$ is
invertible. Points extend by properness and their inverse images
are unramified. Thus the Kummer injection
\[
 J(F)/\lambda J(F)\hookrightarrow H^1(F,J[\lambda])
 \simeq(F^\times/F^{\times p})^{s-2}
\]
lands in classes whose valuations outside $S$ are multiples of $p$.
In each copy, taking the $p$-th root of the ideal outside $S$ gives
a class killed by $p$ in the $S$-ideal class group. The kernel
consists of $S$-units modulo $p$-th powers. As this class group is
a quotient of the ordinary one, its $p$-torsion has dimension at
most $\log h_F/\log p$ for the class number $h_F$ of $F$.

For $p=2,3$ the class number is one and the $S$-unit contribution
per copy has dimension $1+|S|$, including roots of unity. Thus
\[
 r\le4(1+|S|)\le4\left(1+\frac{2\log(6H^{21})}{\log2}\right)
 <1300\log L .
\]
For $p\ge5$ we have $g=(p-1)/2$ and the $S$-unit dimension is
$g+|S|$. By Minkowski's bound and the cyclotomic discriminant,
every ideal class contains an integral ideal of norm at most
$p^{(p-2)/2}$. Counting these ideals with the Dedekind zeta function
gives
\[
 h_F\le p^{p-2}\zeta_F(2)
 \le p^{p-2}\zeta(2)^{p-1}\le p^{2p-2}.
\]
There is one place above $p$. At any other rational prime $q$ the
residue degree $f$ satisfies $q^f\equiv1\bmod p$, so at most
$(p-1)\log q/\log p$ places lie above $q$. Consequently
\[
 r\le g+|S|+\frac{\log h_F}{\log p}
 \le 6g+2g\frac{\log(2W)}{\log p}.
\]

\paragraph{The point count.}
For $p=2,3$, $g\le4$ and $\log(1+3(\log g)/g)<1$, so the logarithm
of the bound in \eqref{yyz-bound} is at most
$13\log10+8\log4+1300\log L<0.6L$. For $p\ge5$,
$(1+3(\log g)/g)^r\le g^{3r/g}$, giving
\[
 \#\mathcal C(\mathbb Q)\le10^{13}p^{26}(2W)^6
 \le 10^{13}2^6 k^{0.52} L^{180}< k^{3/5},
\]
since $W\le H^6$. Both comparisons follow at $L=200000$ and
improve thereafter by differentiation.
\end{proof}

In Lemma~\ref{groups} there are at most
$H^{11}$ patterns $(h_1,\ldots,h_5,b_0,\ldots,b_5)$.
One occurs in at least $k/(100LH^{11})\ge k/L^{57}$ disjoint
groups. Dividing $T_{i_j}=T_i+fh_jd$ by $f$ yields
\eqref{cyclic-system} with $x_j=X_{i_j}$. Distinct groups have
distinct first roots because these roots are pairwise coprime
and exceed one. Since $k/L^{57}>k^{3/5}$,
Lemma~\ref{lem:pattern-points} forces
\begin{equation}\label{pbound}
                      p>k^{0.02}>4L^{200}.
\end{equation}
For the second inequality use $0.02L>200\log L+\log4$.

\section{Two sieve estimates}

In Section~\ref{sec:cost} we shall have to keep three terms free
of small prime factors. Later we shall need to impose a fourth
condition on an auxiliary variable. In both applications the
interval is long compared with the sieving limit. We record the
bounds for the three ranges of parameters used below.

\begin{lemma}\label{sieve}
For each prime $5\le q\le X$ forbid at most $b$ residue classes
modulo $q$. Write $\rho_q$ for their fraction and
$\Pi=\prod_{5\le q\le X}(1-\rho_q)$. In any of the ranges
\[
\begin{array}{c|c|c}
 b&\log X&m\\ \hline
 4&\ge400&\ge X^{100}\\
 4&=1000&\ge X^{51}\\
 3&=1000&\ge X^{38}
\end{array}
\]
the number of survivors among $m$ consecutive integers lies between
$0.999m\Pi$ and $1.001m\Pi$. Moreover
$\Pi\ge\max\{X^{-0.2},e^{-10}(\log X)^{-9}\}$.
\end{lemma}

\begin{proof}
We have $-\log(1-\rho_q)\le c\rho_q$ with $c=2.1$ for $b=4$ and
$c=1.53$ for $b=3$. Both product bounds follow from \eqref{rec},
since $-\log\Pi\le bc(\log(1+\log X)+1+6/\log X)$.

Take the blocks $X^{2^{-j-1}}<q\le X^{2^{-j}}$, starting at $j=0$,
as long as the lower endpoint is at least $e^{50}$. Put all the
remaining primes in a final block below $e^{100}$. Let $\mu$ be the
sum of the $\rho_q$ in a block. By \eqref{rec} we have
$\mu\le b(\log 2+12/50)$ in an ordinary block and
$\mu\le b(\log101+1+6/100)$ in the last. We use the following
upper bounds and odd truncation orders $s$.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\text{ordinary}}&\multicolumn{2}{c}{\text{final}}\\
 b&\mu\le&s&\mu\le&s\\\hline
 4&3.75&21+2j&23&121\\
 3&2.81&15+2j&17.1&91
\end{array}
\]

In each block let $I_j$ indicate survival and $U_j$ be its
inclusion--exclusion sum through order $s-1$. Write $D_j$ for the
sum of products of forbidden indicators at order $s$. Bonferroni's
inequalities give $0\le I_j\le U_j$ and $U_j-I_j\le D_j$. Hence
\[
 \prod_j U_j-\sum_j D_j\prod_{i\ne j} U_i
 \ \le\ \prod_j I_j\ \le\ \prod_j U_j .
\]
First average over independent uniform residues at all primes.
Then $\mathbb E D_j/\mathbb E I_j\le e^{c\mu}\mu^s/s!$.
With the displayed bounds, the first ordinary ratio is below
$0.00031$, successive bounds decrease by a factor below $0.04$,
and the last block contributes less than $10^{-12}$. Their sum
is below $0.0004$. By independence of the blocks the upper mean
is at most $e^{0.0004}\Pi$, and the subtracted terms have total
mean at most $0.0004 e^{0.0004}\Pi$. Both bounding means are
therefore within $0.0005\Pi$ of $\Pi$.

Now sum over the interval. Each specified intersection of residue
classes costs a rounding error of at most one by the Chinese
remainder theorem. A subset of primes occurs at most once in each
bounding expansion, since at most one block can reach its odd
order. If $v$ is the product of these primes, then
\[
 \frac{\log v}{\log X}
 \le\sum_{j\ge0}(s_0+2j)2^{-j}+\frac{100s_f}{\log X},
\]
where $s_0,s_f$ are the first and final orders. In the first row
we may take $V=X^{77}$ as an upper bound for $v$, since
$2\cdot21+4+121/4<77$. When
$\log X=1000$ there are just four ordinary blocks, and the final
block ends at $X^{1/16}$. In that case we may take
\[
 \frac{\log V}{\log X}
 =\sum_{j=0}^3(s_0+2j)2^{-j}+\frac{s_f}{16}
 =\begin{cases}
 49.6875 & (b=4),\\
 36.5625 & (b=3).
 \end{cases}
\]
For each squarefree $v$ there are at most $4^{\omega(v)}$
assignments, the number of ordered factorizations of $v$ into four
positive integers. Summing over $v\le V$ gives at most $V(1+\log V)^3$
by three harmonic sums. In each row this is less than
$0.0001mX^{-0.2}\le0.0001m\Pi$, which proves the lemma.
\end{proof}

\paragraph{An upper bound for rough terms.}
We shall also use the following elementary form of Selberg's sieve.
In a progression of $N$ positive integers with difference $d\ge1$,
the number with no prime factor at most $V>1$ is at most
\begin{equation}\label{rough-sieve}
 \frac{NP}{\log V}+V^4,\qquad
 P=\prod_{\substack{q\le V\\q\mid d}}(1-1/q)^{-1}.
\end{equation}
Indeed, let $\mathcal S$ consist of the squarefree $e\le V$ coprime
to $d$. Then
\[
 G=\sum_{e\in\mathcal S}\frac1{\ph(e)}
   \ge\sum_{\substack{m\le V\\(m,d)=1}}\frac1m
   \ge\frac{\log V}{P}.
\]
For the first inequality, the reciprocals of all integers of radical
$e$ sum to $1/\ph(e)$. For the second, split each integer up to $V$
into its part supported on primes of $d$ and its coprime part.
The sum of the reciprocals of all possible first parts is at most $P$.

On the divisor-closed set $\mathcal S$ choose weights by inverting
\[
 y_j=\sum_{\substack{e\in\mathcal S\\j\mid e}}\frac{\lambda_e}{e}
     =\frac{\mu(j)}{\ph(j)G}\quad(j\in\mathcal S).
\]
Since $\sum_j|y_j|=1$, inversion gives
$\lambda_1=\sum_j\mu(j)y_j=1$ and $|\lambda_e|\le e$.
Each surviving term $z$ contributes one to the sum
\[
 \sum_z\left(\sum_{\substack{e\in\mathcal S\\e\mid z}}\lambda_e\right)^2
 \le N\sum_{e,f\in\mathcal S}\frac{\lambda_e\lambda_f}{[e,f]}+V^4
 = N\sum_{j\in\mathcal S}\ph(j)y_j^2+V^4=\frac NG+V^4 .
\]
Here $z$ runs over the progression and $[e,f]$ denotes the least
common multiple. Since $([e,f],d)=1$, the count of multiples of
$[e,f]$ differs from $N/[e,f]$ by at most one.
The rounding error is at most $(\sum_e|\lambda_e|)^2\le V^4$,
and the equality uses $\sum_{j\mid(e,f)}\ph(j)=(e,f)$.
This proves \eqref{rough-sieve}.

\section{Simultaneous reductions of Frey curves}\label{sec:frey}

The remaining exponents satisfy \eqref{pbound}. A triple of terms
will give a restriction on the reduction of its first term at many
primes. We shall need the restrictions to hold for the \emph{same}
collection of triples at every prime.

Consider indices $i+fh_j$ with $f\ge1$ and
$0=h_0<h_1<h_2<k^{1/500}$ such that
\[
 T_{i+fh_j}/f=b_jX_j^p,\qquad 1\le b_j<k^{1/500}.
\]
Here $f,h_j,b_j$ are integers and the $X_j$ are pairwise coprime
positive integers supported on primes above $k$. We allow $X_j=1$.
Fix the pattern $(h_1,h_2,b_0,b_1,b_2)$ and write
\[
 A_0=(h_2-h_1)b_0,\quad A_1=h_2 b_1,\quad A_2=h_1 b_2,
 \qquad W=A_0 A_1 A_2 .
\]

\begin{lemma}\label{mod}
There is a partition of the triples of this pattern into at most
$32W(1+\log W)$ classes, independent of $q$, with the following
property. For each class and each prime
$5\le q\le k$ with $q\nmid dpW$, there is a set
$\Omega_q\subseteq\mathbb F_q$ such that throughout the class
\begin{equation}\label{omega}
 \frac{T_i/f}{d}\bmod q\in\Omega_q,\qquad
 |\Omega_q|\le600\sqrt q(\log q)^2(1+4\sqrt q/p).
\end{equation}
The quotient $T_i/f$ is formed in the integers before reduction,
even when $q\mid f$.
\end{lemma}

\begin{proof}
Put $U=A_0X_0^p$ and $V=A_2X_2^p$. Then $U+V=A_1X_1^p$.
Their common divisor $(U,V)$ divides $W$, since all $A_j$ are
below $k$ and the $X_j$ are pairwise coprime. Divide $U,V$ by
$(U,V)$ to get $u,v$. The Frey curve and its invariants are
\[
 y^2=x(x-u)(x+v),\qquad
 \Delta=16(uv(u+v))^2,\qquad c_4=16(u^2+uv+v^2).
\]
At every odd prime dividing $\Delta$ just one of $u,v,u+v$ vanishes
modulo that prime. Hence $c_4$ is a unit, the model is minimal
and the reduction is multiplicative. Outside $2W$ every bad prime
exceeds $k$ and the valuation of $\Delta$ there is a multiple of $p$.
This includes $p$ if it is bad, since $p>A_j$ for each $j$.

As $p>163$, a rational $p$-isogeny is impossible by
Mazur~\cite[Theorem~1]{Mazur}, so the representation on the
$p$-torsion is irreducible. The conductor exponent at $2$ is
at most eight~\cite[Theorem~IV.10.4]{SilAdv}. Write $N$ for the
conductor and $\Delta_{\min}$ for the minimal discriminant. The
level in Bennett and Siksek~\cite[(3), Theorem~3 and Lemma~2.1]{BS} is
\[
 N_0=N\bigg/\!\!\prod_{\substack{q\parallel N\\ p\mid v_q(\Delta_{\min})}}q .
\]
Every odd bad prime outside $W$ has conductor exponent one and is
removed in this product, including $p$ itself if it is bad.
Modularity~\cite{BCDT} and Ribet's level lowering~\cite{Ribet},
in the form just cited, therefore give a weight-two newform
of trivial character and level $N_0$ dividing
\[
                 2^8\prod_{\substack{q\mid W\\q\ {\rm odd}}} q
\]
and a prime of its coefficient field above $p$ giving the trace
congruences at all good primes away from $p$.

Choose a representative of each Galois orbit of these newforms,
transporting the prime above $p$ by the same conjugation. For each
triple choose one such pair of representative and prime, and group
the triples by this pair. The number of primes over $p$ is at most
the degree of the coefficient field, which is the size of the orbit.
All the normalized newforms in question, including their conjugates,
are linearly independent in $S_2(\Gamma_0(256W))$ by multiplicity
one for the Hecke operators away from $256W$. The genus formula,
with at least two cusps, bounds the dimension by
\[
 32W\prod_{q\mid W}(1+1/q)\le32W(1+\log W).
\]
For the inequality expand the product and use the harmonic sum up
to $W$.

Fix a prime $q$ as in the lemma. The curves in a class have good
reduction at $q$. Their integer traces are congruent modulo $p$,
so Hasse's bound permits at most $1+4\sqrt q/p$ traces. For a
fixed trace $a$, put $\delta=a^2-4q<0$. By
Schoof~\cite[Proposition~2.2 and Theorem~4.6]{Schoof}, the number
of $\mathbb F_q$-isomorphism classes is
\[
 H(\delta)=\sum_e h(\delta/e^2),
\]
where $e$ runs over positive integers for which $\delta/e^2$ is a
quadratic order discriminant and
$h$ is the ordinary class number. This formula includes trace zero
because $q$ is prime. For $a\ne0$ we have $q\nmid a$ since $q\ge5$.
The quadratic class number formula gives
$h(D)\le\sqrt{|D|}(2+\log|D|)$. Indeed, sum the series for the
Kronecker character of discriminant $D$ through one period and
bound the tail by partial summation. The period sum vanishes
even when $D$ is not fundamental.
Thus
\[
 H(\delta)\le2\sqrt q(2+\log(4q))(1+\log(2\sqrt q))
 \le100\sqrt q(\log q)^2 .
\]
Finally, for $z=(T_i/f)/d$ in $\mathbb F_q$,
\[
 w=\frac{u}{u+v}=\frac{(h_2-h_1)z}{h_2(z+h_1)},\qquad
 j=256\frac{(1-w+w^2)^3}{w^2(1-w)^2}.
\]
The denominators are units and $w$ is a nonconstant fractional
linear function of $z$. Each $j$ therefore permits at most six
values of $z$, proving \eqref{omega}.
\end{proof}

\section{The prime divisors of the common difference}\label{sec:cost}

Primes dividing $d$ give no restriction in \eqref{omega}. Since
$d$ is unbounded, it could at first seem to contain every useful
prime. On the other hand, each prime dividing $d$ is absent from
the product in \eqref{fact}. A large sum $E_d$ would force
the geometric mean of the $a_i$ on $I_0$ far below $k$. We bound the number of
times each small part can occur by using \eqref{omega} at the
primes that remain.

\begin{proposition}\label{cost}
We have
\[
 E_d:=\sum_{\substack{q\le k\\q\mid d}}\frac{\log q}q\le235,\qquad
 E:=\sum_{\substack{q\le k\\q\mid dp}}\frac{\log q}q<236 .
\]
\end{proposition}

\begin{proof}
Write $m(a)=\#\{i\in I_0:a_i=a\}$ and put
\[
 P_-=\frac1k\sum_{a\le k}m(a)\log(k/a).
\]
By \eqref{fact}, $v_q((k-1)!)\ge k/q-2$ and \eqref{prime},
\[
 kP_-\ge(k-1.261k/L)L-(kL-k+1)+kE_d-4k,\qquad E_d\le P_-+5.
\]

\smallskip\noindent\emph{Counting triple starts.}
For $a\le k$ put $t=k/a$. The indices counted by $m(a)$ are
$i=i_*+au$ for a fixed $0\le i_*<a$ and integers $0\le u<t$.
Take triples of successive $u$ in increasing order. Their spans
sum to at most $2t$ since each gap occurs at most twice.
For $40\le H\le L^3$, at most $2t/H$ starts have span above $H$.
All shorter triples satisfy Lemma~\ref{mod} with $f=a$, $b_j=1$,
$h_2\le H$. Their total number of classes over all patterns is at most
\[
 32(1+3\log H)\sum_{h\le H}\frac{h^4-h^2}{6}
 \le1.25H^5(1+3\log H),
\]
since $\sum_{1\le j<h}jh(h-j)=(h^4-h^2)/6$ and
$\sum_{h\le H}h^4\le(H+1)^5/5$. For any prime $H<q\le k$ with
$q\nmid dp$, the residue $(T_i/a)/d$ is a fixed translate of $u$
modulo $q$. Counting the allowed residues by \eqref{omega} and
allowing for the last two indices gives
\begin{equation}\label{startcount}
 \begin{split}
 m(a)&\le 2+2t/H+B(t/q+1),\\
 B&=750H^5(1+3\log H)(\log q)^2(\sqrt q+4q/p).
 \end{split}
\end{equation}

\smallskip\noindent\emph{Finding an auxiliary prime.}
Put $Q=L^{35}$. There is a prime $q$ in $(Q,k]$ not dividing $dp$.
Otherwise consider $T_i,T_{i+6},T_{i+12}$ for $0\le i<k-12$.
The three terms agree modulo six. Since $(n,d)=1$, at most one
class of $i$ is forbidden at each of $2$ and $3$. Fix an allowed
class modulo six. For each prime $5\le r\le Q$ exclude at most three
classes of the progression parameter to avoid $r$ in all terms.
The product $\Pi$ of the local surviving fractions satisfies
\[
 -\log\Pi\le 6.3\sum_{r\le Q}\frac1r
 \le6.3\big(\log(1+\log Q)+1+6/\log Q\big)<9\log\log Q
\]
by \eqref{rec}. Since $\log Q>400$ and $Q^{100}<k^{0.41}$, the
four-class bound of Lemma~\ref{sieve} gives at least
$k/(8(\log Q)^9)$ starts. The number lost to divisibility by $p$
or to the exceptional indices is at most
\[
 3(k/p+1)+3B_k<\frac{k}{8(35\log L)^9}.
\]
Indeed $B_k/k\le e^{-73500}/\sqrt L$ by the geometric mean,
$(35\log L)^9/\sqrt L\le630^9$ by differentiation, and
$0.02L>9\log(35\log L)+\log96$.
All other primes in $(Q,k]$ divide $d$, so a surviving triple
consists of three distinct $p$-th powers in arithmetic progression.
This contradicts Darmon and Merel~\cite[Main Theorem, part~1]{DM},
after dividing the bases by their common gcd.

Take $q$ the least such prime. By \eqref{prime},
$E_d\ge\log q-35\log L-14$. Take $H=L^2$ in \eqref{startcount}
and enlarge $B$ to $B_0=L^{14}(\sqrt q+q/p)$, using
$3000(1+6\log L)<L^2$. Thus $B_0/q\le2L^{-3.5}$.
Put $w=k/B_0$. Bounding each weight by $\log B_0$ plus its
positive excess gives
\[
 P_-\le \log B_0+\frac1k\sum_{a\le w}m(a)\log(w/a),\qquad
 m(a)\le(2/L^2+B_0/q)k/a+B_0+2 .
\]
Using $\sum_{a\le w}\log(w/a)\le w$ by integration for the
constant term and $\sum_{a\le w}1/a\le 1+L$ for the other gives
\[
 P_-\le\log B_0+(2/L^2+B_0/q)(1+L)L+(B_0+2)/B_0<\log B_0+5.
\]
Since
\[
 \log B_0\le14\log L+\log 2+\log q-\min\{\tfrac12\log q,\log p\},
\]
comparison with $\log q-35\log L-14\le E_d\le P_-+5$ gives
$\min(\tfrac12\log q,\log p)\le49\log L+25$.
As $\log p>0.02L$, this implies $\log q\le103\log L$ and hence
$E_d\le\log B_0+10<67\log L$.

\smallskip\noindent\emph{Choosing a prime for each scale.}
Set $T_{\ast}=0.525E_d+94<L/2$. For $x=\log t\ge T_{\ast}$, put
\[
 y=x-T_{\ast},\qquad H=\min(L^3,40e^{y/14}),\qquad
 v=\min(x,L-E_d/2-7).
\]
There is a prime
\[
 e^{v-E_d/2-7}<q\le e^{v+E_d/2+7}\le k,\qquad q\nmid dp,
\]
since the sum of $(\log q)/q$ on the interval is at least $E_d+2$
by \eqref{prime}. The lower endpoint exceeds $H$, and $\log q\le2x$.
To bound $\sqrt q/t$ use $q\le te^{E_d/2+7}$. For $1/\sqrt q$
use $q>\min(te^{-E_d/2-7},ke^{-E_d-14})$. Thus in \eqref{startcount}
\begin{align*}
 &(\sqrt q+4q/p)(1/q+1/t)\\
 &\quad\le 2e^{-(x-E_d/2-7)/2}+2e^{-(L-E_d-14)/2}+8e^{E_d/2+7}/p\\
 &\quad\le 2e^{-(x-E_d/2-7)/2}+2e^{-0.0055L},
\end{align*}
by $E_d\le67\log L$ and \eqref{pbound}. The last exponential
contributes at most $L^{19}e^{-0.0055L}<L^{-3}$ to $m(a)/t$,
since $1500(1+9\log L)L^{17}<L^{19}$. Use
$1+3\log H\le13+y/4$, $H^5\le40^5 e^{5y/14}$ and
$x^2e^{-0.0125E_d}\le(94+y)^2$ to obtain
\begin{align*}
 \frac{m(a)}t&\le\frac2t+\frac3{L^3}+G(y),\\
 G(y)&=0.05e^{-y/14}
       +6000\cdot40^5e^{-43.5}(13+y/4)(94+y)^2e^{-y/7}.
\end{align*}

\smallskip\noindent\emph{Summing the excess.}
Now give every index weight $T_{\ast}$. With $w=ke^{-T_{\ast}}$, we need only
bound the excess $\sum_{a\le w}(m(a)/t)y/a$ where $y=\log(w/a)$.
The first two terms of the bound for $m(a)/t$ contribute at most
$2e^{-T_{\ast}}+3(1+L)/L^2<0.001$. For $a=1$ we have $y>L/2$ and
$yG(y)<0.001$. If $a\ge2$ and $a-1\le s\le a$, then
$z=\log(w/s)$ satisfies $y\le z\le y+\log2$.
Thus $yG(y)\le2^{1/7}zG(z)$ by the positive polynomial coefficients.
Integrating with $ds/s$ gives
\[
 \sum_{2\le a\le w}\frac{yG(y)}a\le2^{1/7}
 \int_0^\infty zG(z)\,dz<12 .
\]
In fact the integral is
$9.8+6000\cdot40^5e^{-43.5}\cdot49(16.5\cdot94^2+511\cdot94+5880)$.
Consequently $E_d\le P_-+5<0.525E_d+111.01$, whence
$E_d\le235$ and $E<236$.
\end{proof}

\begin{lemma}\label{const}
There is one pattern of triples from Lemma~\ref{mod} with
$h_2\le4\cdot10^6$, $b_j\le1.2\cdot10^7$, and one class
for this pattern containing at least $ke^{-198}$ pairwise
disjoint triples with $1\le f\le k$.
\end{lemma}
\begin{proof}
Use the weights $\log^+(3k/a_i)$ on $I_0$. The total exceeds
$0.835k$ as in Lemma~\ref{groups}. We first discard indices
with $x=\log(k/a_i)>365$ at a cost less than $0.01k$.
Indeed the proof of Proposition~\ref{cost} gives $T_{\ast}\le217.375$ and
$m(a)/t\le 2/t+3/L^3+G(x-T_{\ast})$ there, with
$G(y)\le0.051e^{-y/14}$ for $y\ge147$ by substitution and
monotonicity of $(13+y/4)(94+y)^2 e^{-y/14}$.
As in the final integral comparison there, the discarded weight
divided by $k$ is at most
\[
 0.001+2^{1/7}\cdot0.051
 \int_{365}^\infty (x+2)e^{-(x-217.375)/14}\,dx<0.01 .
\]
Here the $0.001$ accounts for $2/t$, $3/L^3$, and $a=1$.

Set $U=4\cdot10^6$. For positive weights with $a_i=a\le k/U$,
consider triples of successive occurrences in each class $a$.
Take $f=a$. At most two final occurrences per class fail to start
a triple, costing at most $2k(1+\log(3U))/U<0.001k$.
Spans above $aU$ cost less than $0.07k$, since we lose at most
$2k/(aU)$ starts per class and
\[
 \sum_{ke^{-365}\le a\le k}\frac{\log(3k/a)}a
 \le (365+2)^2 .
\]
This bound follows from the harmonic sum and $ke^{-365}>1$.

For $k/U<a_i<3k$, assign $i$ to the least divisor $f$ of $a_i$
exceeding $k/U$. For each $f$ the indices lie in a single class
modulo $f$. Any successive three thus give an admissible triple
with $h_2<U$, $b_j<3U$. Losing up to two final occurrences for each
$f\le k/200$ costs at most $2(k/200)(1+\log600)<0.075k$.
For $f>k/200$ minimality implies every prime factor of $f$ exceeds
$V=U/200=20000$. The number of positive integers through $s$
free of primes at most $V$ is at most $0.102s+V^{61}$ by the
inclusion--exclusion argument of Lemma~\ref{groups}, using
$1/\log V+6^{61}/61!<0.102$. Hence by partial summation the last
lost weight is at most $2(0.102\cdot3k+V^{61}\log(3k))<0.613k$.

The surviving starts thus have total weight above
\[
 (0.835-0.01-0.001-0.07-0.075-0.613)k>0.061k .
\]
Each has weight at most 367.
In each list of occurrences one residue class of starting positions
modulo three retains at least one third of the starts and the resulting
triples are pairwise disjoint. Thus there are at least $k/20000$
disjoint triples. Writing $H=1.2\cdot10^7$, the number of patterns
is at most $H^5$, and Lemma~\ref{mod} gives at most
$32H^6(1+6\log H)$ classes per pattern. The result follows from
$20000\cdot32H^{11}(1+6\log H)<e^{198}$.
\end{proof}

\section{A common rational intercept}\label{sec:plane}

Our aim is to find a reduced fraction $C/D$ of bounded denominator
for which $Dn+Cd$ is divisible by nearly every prime up to $k$
outside $dp$. We use three ranges of primes. The first forces most
of the pairs $(f,i)$ onto lines over $\mathbb Q$. Larger primes
force the lines to have the same intercept. Smaller primes bound
its denominator by restricting the number of possible slopes.

Compare Xu~\cite[Proposition~4.1 and (4.1)]{Xu}. The intercept
$v$ there corresponds to our $C/D$, and the congruence
$v\equiv-n/d\bmod q$ gives the divisibility of $Dn+Cd$ when
$q\nmid dD$. We will need explicit bounds for the height of the
intercept and the product of the exceptional primes.

Use the class in Lemma~\ref{const} to obtain a set $\mathcal S$
of at least $ke^{-198}$ distinct pairs $(f,i)$ in $[0,k]^2$.
For every $1.2\cdot10^7<q\le k$ with $q\nmid dp$ we have
\begin{equation}\label{lines}
           i+n/d=\omega f\pmod q,\qquad\omega\in\Omega_q.
\end{equation}
Here and throughout this section we use the same class and the
same set $\mathcal S$ for all $q$. Every prime divisor of $W$ is
at most $1.2\cdot10^7$. Equations \eqref{pbound} and
\eqref{omega} give the bounds
\begin{align}
 |\Omega_q|&\le q^{0.7} &&(e^{100}\le q\le L^{400}),\label{omega7}\\
 |\Omega_q|&\le q^{0.6} &&(e^{200}\le q\le L^{400}),\label{omega6}\\
 |\Omega_q|/q&\le L^{-190} &&(L^{400}<q\le k).\label{big}
\end{align}
For the first two, $4\sqrt q/p<1$ and
$1200(\log q)^2\le q^{0.2}$ or $q^{0.1}$ in the indicated ranges.
The last estimate follows from
$600L^2(L^{-200}+4/p)<L^{-190}$.

\subsection{An auxiliary polynomial}\label{sec:determinant}
We use a determinant argument in the spirit of
Heath-Brown~\cite{HB}. Here each prime supplies a polynomial
vanishing modulo that prime on the whole set of pairs.
Let $\mathcal Q$ be the primes $L^{17}<q\le L^{40}$ not dividing
$dp$. By \eqref{prime} and Proposition~\ref{cost},
\[
             \sum_{q\in\mathcal Q}\frac{\log q}q
                    \ge23\log L-12-236>30 .
\]
Set $m=\lceil L^{26}\rceil$ and $B=\binom{m+2}2$. Evaluate
all $B$ monomials $X^aY^b$ of total degree at most $m$ at any
$B$ pairs in $\mathcal S$. The determinant $\Delta$ satisfies
$|\Delta|\le B!k^{mB}\le\exp(2m^3L)$.

For $q\in\mathcal Q$ we have $\log q>200$, so
\eqref{omega6} gives $|\Omega_q|\le q^{0.6}$. Lift
$\prod_{\omega\in\Omega_q}(Y+n/d-\omega X)$ to an integral
polynomial $F_q$ of total degree $r=|\Omega_q|\le L^{24}$ monic
in $Y$. Replace each column by the evaluation of
\[
                 X^aY^{b-rt}F_q^t,\qquad t=\lfloor b/r\rfloor .
\]
The change is unit triangular in order of $Y$-degree since
all other terms have lower $Y$-degree and total degree at most
$m$. Each column is now divisible by $q^t$. For at least $m/5$
values $m/4\le b\le m/2$ we have $t\ge m/(8r)$, with at least
$m/2$ choices of $a$. If $\Delta\ne0$, this gives
\[
 \log|\Delta|\ge\frac{m^3}{100}
             \sum_{q\in\mathcal Q}\frac{\log q}{|\Omega_q|}
 \ge\frac{m^3 L^6}{100}\sum_{q\in\mathcal Q}\frac{\log q}q
 >0.30m^3L^6,
\]
since $q^{0.4}>L^6$. This exceeds $2m^3L$. Thus all the maximal
minors vanish and a nonzero polynomial of degree at most $m$
vanishes on $\mathcal S$.

\subsection{The line components and their common intercept}\label{sec:components}
The zero set of an irreducible real factor $G$ of degree $r\ge2$
contains at most
$100r^3 k^{2/3}$ lattice points of $[0,k]^2$. Indeed, the
univariate case has no real zeros. Otherwise remove vertical lines
through zeros of the leading coefficient in $Y$ and through
intersections with $G_X=0$, $G_Y=0$ or
\[
       G_{XX}G_Y^2-2G_{XY}G_XG_Y+G_{YY}G_X^2=0 .
\]
If $G$ divides the last expression, each real branch with
$G_Y\ne0$ has zero second derivative, giving a line factor, so
all real points already have $G_Y=0$. Otherwise B\'ezout gives
at most $6r^2$ removed lines, each with at most $r$ points.
Here a common complex factor would give a real one by including
its conjugate. In the preceding case where $G$ divides the
curvature expression, it suffices to discard the intersections with
$G_Y=0$, again by B\'ezout.
In each remaining strip the implicit function theorem and the
nonvanishing leading coefficient give at most $r$ smooth graphs.
Each is monotone and strictly convex or concave, so gives at most
one arc in the square. We use Jarn\'ik's argument~\cite{Jarnik}.
Consecutive lattice points on the arc
give distinct integer difference vectors of total $\ell^1$ length
at most $2k$. At most $9 k^{2/3}$ distinct vectors have length at
most $k^{1/3}$ and at most $2k^{2/3}$ longer ones occur.
Thus the bound follows from
$6r^3+(6r^2+1)r\cdot12k^{2/3}\le100r^3k^{2/3}$.

Together the nonlinear factors take at most $100m^3k^{2/3}$ pairs.
Discard also lines with fewer than $k/L^{50}$ pairs.
Since $m\le2L^{26}$, we lose in all at most
\[
 800L^{78}k^{2/3}+2kL^{-24}<(e^{-198}-e^{-199})k .
\]
For every prime
$\sqrt k<q\le k$ not dividing $dp$, a vertical line has at most
$2k|\Omega_q|/q$ pairs by \eqref{lines}. Such primes exist by
\eqref{prime} and Proposition~\ref{cost}, so \eqref{big} excludes
vertical lines among the remaining ones. Each remaining line is
therefore rational with equation
\[
   i=(a/b)f+C/D,\quad (a,b)=(C,D)=1,\quad b,D>0 .
\]
Lattice differences are multiples of $(b,a)$, whence
$\max(|a|,b)\le2L^{50}$, $D\mid b$, and $|C|\le4kL^{50}$.

For each such line and every $L^{400}<q\le k$ with $q\nmid dp$,
we claim $q\mid Dn+Cd$.
Otherwise \eqref{lines} on this line gives
$(\omega-a/b)f=C/D+n/d\ne0\pmod q$,
since $b,D<q$. This allows at most $|\Omega_q|$ residues of $f$,
hence at most $2kL^{-190}$ pairs by \eqref{big}, a contradiction.
The intercept is the same on all the lines. Indeed, the numerator
of the difference of two intercepts, of absolute value at most
$16kL^{100}$, is divisible by all these primes. The logarithm of their product
is at least $\sqrt k(L/2-12-236)>2L$ by \eqref{prime} and
Proposition~\ref{cost} applied to $(\sqrt k,k]$. Hence the
numerator is zero.
Denote this common intercept by $C/D$.

\subsection{Counting slopes}\label{sec:slopes}
We show that a line of bounded slope height carries many pairs. For $e^{1050}\le R\le 2L^{50}$ consider
the lines of height $R\le\max(|a|,b)<2R$.
Discard those with fewer than $k/R^3$ pairs. This costs at most
$10k/R$ since the number of possible slopes is at most $10R^2$.
Write $s$ for the number of lines left in this interval.

Take the set $\mathcal Q_R$ of primes in $(R^{0.15},R^{0.45}]$
not dividing $dp$. These lie between $e^{100}$ and $L^{400}$,
so \eqref{omega7} applies. By \eqref{prime} and Proposition~\ref{cost},
\[
          \sum_{q\in\mathcal Q_R}\frac{\log q}{q}
                   \ge0.30\log R-12-235-1\ge67 .
\]
For a given line call $q$ good if $q\nmid b$, $q\mid Dn+Cd$
and $a/b\bmod q\in\Omega_q$. At every other prime of $\mathcal Q_R$,
the $f$ on this line occupy at most $q^{0.7}$ classes. Indeed if
$q\mid b$ they occupy just one by the lattice differences. Otherwise
use \eqref{lines} and the preceding equation for $f$, allowing
also the case of right side zero but slope outside $\Omega_q$.

For each line the product of its primes that are not good is
at most $R^{12}$. If larger, choose a subproduct $V$ between
$R^{12}$ and $R^{12.45}<k$, using
$12.45(\log2+50\log L)<L$. The Chinese remainder theorem gives
at most $V^{0.7}$ residues of $f$ modulo $V$ and thus at most
$2kV^{-0.3}<k/R^3$ pairs, impossible. Thus each line
loses weight at most $12\log R/R^{0.15}<1$ in the preceding
weighted sum.

We now count collisions of slopes by the larger sieve, as in
Xu~\cite[(4.4)]{Xu}.
Let $s_q$ count the lines good at $q$. In the measure with weights
$(\log q)/q$, primes with $s_q\ge s/2$ therefore have total weight
at least 65 if $s>0$. If $s>8 R^{0.315}$, the slopes of the good
lines, occupying at most $q^{0.7}$ residues, give at least
\[
       s_q^2/q^{0.7}-s_q\ge s^2/(8q^{0.7})
\]
ordered collisions of distinct slopes at each of these primes.
Every pair of distinct lines can collide only at prime divisors of
a nonzero determinant $a b'-a'b$ of absolute value at most $8R^2$.
Summing with weight $\log q$ gives
\[
       s^2\log(8R^2)\ge (65/8)s^2 R^{0.045},
\]
a contradiction for $R\ge e^{1050}$. Hence $s\le8R^{0.315}$.
Each line carries at most $1+k/R$ pairs. Summing
$10k/R+16 k R^{-0.685}$ over $R=e^{1050}2^j$, $j\ge0$,
costs less than $ke^{-700}$.

\subsection{The exceptional primes}\label{sec:exceptional}
At least $k e^{-200}$ pairs now lie on lines of height below
$e^{1050}$. There are fewer than $4e^{2100}$ such slopes, so
some line has at least $ke^{-2302}$ pairs. On this line
$D\le b$ and $|C|\le k(D+D|a|/b)\le 2ke^{1050}$. In particular,
\begin{equation}\label{align}
 J:=\max(D,|C|/k)\le e^{1052},\quad M_0=Dn+Cd,\quad
                       DT_i=M_0+d(Di-C).
\end{equation}
Here $M_0\ne0$, since otherwise coprimality gives $d=D$, $n=-C$,
contrary to $M\ge k^2$. Put $X=e^{1000}$ and
\[
           \mathcal B=\{q\text{ prime}:X<q\le k,\ q\nmid dpM_0\}.
\]
Every such $q$ is at most $L^{400}$. On our chosen line, $f$
occupies at most $q^{0.6}$ classes by \eqref{omega6}, again using
the lattice difference condition when $q\mid b$. We get
\begin{equation}\label{badprod}
                          \prod_{q\in\mathcal B}q\le e^{6000}.
\end{equation}
Indeed otherwise a subproduct $V$ between $e^{6000}$ and
$e^{6000}L^{400}<k$ gives at most $V^{0.6}$ residues of $f$ modulo
$V$, hence at most $2kV^{-0.4}<ke^{-2302}$ pairs.
As each factor exceeds $e^{1000}$, we have $|\mathcal B|\le5$.

\section{Three denominators with variable spacing}\label{denominatorsec}

Recall from \eqref{align} and \eqref{badprod} that $(C,D)=1$,
$1\le D\le J=\max(D,|C|/k)\le e^{1052}$ and
\[
 M_0=Dn+Cd\ne0,\qquad DT_i=M_0+d(Di-C).
\]
With $X=e^{1000}$, the primes in
$\mathcal B=\{q\text{ prime}: X<q\le k,\ q\nmid dpM_0\}$ have product at most
$e^{6000}$. Proposition~\ref{cost} gives
$E=\sum_{q\mid dp,\,q\le k}(\log q)/q<236$.

We seek three indices for which $Di-C$ is proportional to the
reciprocal of a denominator $u_j$. If we can make the small part
of $T_i$ proportional to $|Di-C|$, the quotient will be affine in
$u_j$. Thus three denominators in arithmetic progression will
suffice. We must vary their spacing as well as their first term.
Fixing one denominator will then leave a variable in which to
sieve the other two.

Put
\[
 N=e^{73000},\qquad Y=\frac{N}{1000J},\qquad
 w=\left\lfloor\frac{Y}{36D}\right\rfloor .
\]
In particular $\log w>70880$ and $3N<k$.

\begin{lemma}\label{denoms}
There are integers $N\le u\le2N$ and $h=36Dt$, $1\le t\le w$,
such that, for $u_j=u+jh$ $(j=0,1,2)$, the product $U=u_0u_1u_2$
is squarefree, divides $M_0$, is coprime to $dpD$, and has no prime
factor at most $X$.
\end{lemma}

\begin{proof}
For each $h$ in the given range, require $(u,6)=1$ and forbid
$r\mid u_j$ for each $j$ and each prime $5\le r\le X$. Let $P(h)$
denote the product over these primes of the allowed fractions.
The fraction is $1-1/r$ if $r\mid h$ and $1-3/r$ otherwise. Put
\begin{align*}
 P_0&=\prod_{\substack{5\le r\le X\\r\mid D}}(1-1/r)
       \prod_{\substack{5\le r\le X\\r\nmid D}}(1-3/r),\\
 P_1&=\prod_{5\le r\le X}(1-1/r),\qquad
 P_2=\prod_{\substack{5\le r\le X\\r\nmid D}}(1-2/r).
\end{align*}
Then $P(h)\ge P_0\ge e^{-200}$ by Lemma~\ref{sieve}. Applying
the same lemma on each of the two unit classes modulo $6$, with
length within one of $N/6$, leaves at least $0.998 A$ pairs, where
\[
                    A=\frac N3\sum_h P(h)\ge\frac{NwP_0}{3}.
\]

We use two numerical estimates
\[
                   P_1\ge\frac{1.08}{1000},
          \qquad \frac{P_1P_2}{P_0}<1.5 .
\]
Indeed, the logarithmic increase in the inverse Euler product up to
$X$ on passing from $1+1/1000$ to $1$ is at most
\[
 \frac1{1000}\sum_{r\le X}\frac{\log r}{r-1}
 \le\frac{1000+6+3}{1000}
\]
by \eqref{prime} and $\sum_{a\ge2}(\log a)/(a(a-1))<3$.
Since $\zeta(1+1/1000)\le1001$, removing $2$ and $3$ gives
$P_1\ge3/(1001 e^{1.01})$. The logarithm of the second ratio
is at most $\sum_{r\ge5}2/(r(r-3))$ over primes. The terms up
to $19$ together with
$2/(21\cdot18)+\frac13\log(21/18)$, an integral bound for the tail
over all odd integers, sum to less than $0.382<\log 1.5$.

\smallskip
\noindent\emph{Primes dividing $dp$.}
Split the part of $E$ above $X$ at $e^{34900}$ into $E_1$ and
$E_2$, in increasing order. For $X<q\le e^{34900}$ dividing $dp$,
fix $h,j$ and impose $q\mid u_j$. Each unit class modulo $6$ now
gives a progression of length within one of $N/(6q)>X^{38}+2$.
The sieve fractions are unchanged. Thus Lemma~\ref{sieve} bounds
the loss, summed over this range and the three positions, by
\[
        3.006 A\sum_{\substack{q\mid dp\\X<q\le e^{34900}}}\frac1q
        \le0.003006 E_1 A .
\]

If $e^{34900}<q\le k$ divides $dp$ and $u_j$, fix $j$ and write
$v=u_j=mq$. Enlarge the range to $N\le v\le2.002N$. For each such
$v$ with no prime factor at most $X$, sieve $1\le t\le w$.
For a prime $5\le r\le X$ not dividing $D$, the other two entries
$v+(i-j)36Dt$ exclude two distinct classes modulo $r$, since $v$
is a unit and the two offsets are distinct and nonzero modulo $r$.
Primes of $D$ exclude none. There are at most $1.001wP_2$ possible
spacings by Lemma~\ref{sieve}.

If $m>1$ then $Z_q=2.002N/q\ge X$. The number of integers up
to $Z_q$ with no prime factor at most $X$ is at most
$4.2Z_q/1000$. Indeed, apply \eqref{rough-sieve} with $d=1$,
$N$ there replaced by $\lfloor Z_q\rfloor$, and
$V=\min(X,Z_q^{0.24})$. Then $\log V\ge240$ and
$V^4/Z_q\le e^{-40}$, giving the stated bound.
Summing over three positions, the cost divided by $A$
is therefore at most
\[
 9\cdot1.001\,\frac{P_2}{P_0}\,
 \frac{4.2\cdot2.002}{1000}\frac{E_2}{34900}
 \le\frac{9\cdot1.001\cdot1.5\cdot4.2\cdot2.002}{1.08\cdot34900}
       E_2<0.003015 E_2
\]
when $E_2>0$, and zero otherwise.

If $m=1$, count the prime values of $v$ directly. There are fewer
than $1.4N/\log N$ of them. Indeed put $a=\lceil1.001N\rceil$ and
$b=\lceil0.001N\rceil+2$. Those above $a$ divide $\binom{2a}{a}$,
and those in $[N,a]$ divide $\binom ab$ since $a-b<N$ and $b<N$.
Thus their product has logarithm at most
$a\log4+b\log(ea/b)<1.4N$, using
$1.001\log4+0.001\log(1001e)<1.396$.
The relative cost for these values is below
\[
 9\cdot1.001\cdot1.5\cdot\frac{1000}{1.08}\frac{1.4}{73000}
 <0.240.
\]
In total the loss from primes of $dp$ is less than
$(0.240+0.003015\cdot236)A<0.952A$.

\smallskip
\noindent\emph{Exceptional primes and repetitions.}
At most five primes lie in $\mathcal B$. Removing all hits costs
at most $18w(N/X+1)$ pairs. Any remaining prime $q\mid U$ is
at most $3N<k$ and coprime to $dp$, so $q\mid M_0$. In particular
$q\nmid D$, since otherwise $M_0\equiv Cd\not\equiv0\bmod q$.

The cost of $q^2\mid u_j$ for some $q>X$ is at most
$3w(2N/X+\sqrt{3N})$ pairs, by summing $N/q^2+1$ at each spacing.
If $q$ divides two entries it divides $u$ and $h$, hence $t$
as $q\nmid36D$. The additional cost is at most
\[
   \sum_{X<q\le w}(N/q+1)\lfloor w/q\rfloor
        \le w(2N/X+1+\log w).
\]
Together these last three bounds are less than $0.001 A$ by
$P_0\ge e^{-200}$. Since $0.998-0.952-0.001>0$, there is a
surviving pair. Squarefreeness of the product gives $U\mid M_0$.
\end{proof}

\section{Inverting the denominators}\label{sec:inversion}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:unrestricted}]
Choose $u_j,U$ as in Lemma~\ref{denoms}, and put $V_j=U/u_j$.
We will choose a signed integer $z$ so that
\[
 i_j=\frac{zV_j+C}{D},\qquad DT_{i_j}=M_0+dzV_j
\]
give three indices outside the exceptional set, with small parts
in the ratio $V_0:V_1:V_2$.
The same reciprocal choice of indices appears in
Xu~\cite[(5.3) and Lemma~5.2]{Xu}. Here the variable spacing in
Lemma~\ref{denoms} lets us control the size of $U$ explicitly.

\smallskip
\noindent\emph{Admissible indices.}
In $[-C,Dk-C]$ choose the endpoint of larger absolute value.
Restrict $zV_0$ to the interval at distances between $Dk/16$ and
$Dk/8$ inward from that endpoint. The interval for $z$ has length
$Dk/(16V_0)$, and $0<|z|\le2Jk/N^2<k$. Since
$|V_j/V_0-1|\le2h/N$, each $zV_j$ lies within $4Jkh/N<Dk/32$
of $zV_0$. Thus $0\le i_j<k$ once the indices are integral.

For $q=2,3$ choose $i_*$ modulo $q^2$ with
$q\nmid Di_*-C$ and $q^2\nmid n+i_*d$. At most $q+1<q^2$ classes
are excluded by $(C,D)=(n,d)=1$. Combine the choices modulo $36$.
Since $V_j\equiv u^2\bmod 36D$ and $(u,36D)=1$, we can impose
\[
              z\equiv(Di_*-C)(u^2)^{-1}\pmod{36D}.
\]
Then $(z,6D)=1$, and each $i_j$ is integral with
$i_j\equiv i_*\bmod36$. The parts of $T_{i_j}$ supported on $2,3$
are identical, say $b_*$. Write $z=z_*+36Dt$ in this progression.
The number $m_z$ of candidate integers $t$ satisfies
\[
 m_z\ge\frac{k}{576V_0}-1\ge\frac{k}{10368N^2},
 \qquad \log m_z>53990 .
\]

\smallskip
\noindent\emph{Bounding the largest prime of $z$.}
For $5\le q\le X$ exclude divisibility by $q$ in any of
$z,T_{i_0},T_{i_1},T_{i_2}$. This excludes at most four classes
of $t$ modulo $q$. Indeed the coefficients of $t$ are $36D$ in
$z$ and $36dV_j$ in $T_{i_j}$. All $V_j$ are units at these primes,
and primes dividing $D$ or $d$ already miss $z$ or all the terms,
respectively.

To make the later square exclusions affordable, also require
$P\mid z$ for some prime $k^{0.007}<P\le k^{0.014}$ with $P\nmid DU$.
Fewer than $286$ primes in this interval divide $DU$, since
$\log(DU)\le1052+3\log(3N)<2L$. By \eqref{rec} the reciprocal sum
of eligible primes exceeds
\[
                \log 2-\frac{12}{0.007L}-286e^{-0.007L}>0.68 .
\]
Each $P>X$ selects one class of $t\bmod P$, without changing the
sieve fractions for primes through $X$. Since
\[
       \log(m_z/P)\ge0.986L-146000-\log10368>51190,
\]
the four-class bound of Lemma~\ref{sieve} applies on this class,
leaving at least $0.998m_z e^{-200}/P$ choices. Each $z$ occurs
at most $150$ times because $0<|z|<k$. Thus more than
$0.0045m_z e^{-200}$ distinct candidates remain. Every prime
factor of $z$ is at most
\[
 Z=\max\{k^{0.014},\,2Jk^{0.993}/N^2\}<m_z e^{-330}.
\]
Indeed the first entry is at most $m_z e^{-51190}$, and for the
second the log of the ratio to $m_z$ is at most
$\log20736+1052-0.007L<-338$.

\smallskip
\noindent\emph{Exact valuations.}
For each $q\mid U$ exclude $q\mid z$ and, at the two positions
with $q\mid V_j$, exclude
\[
                  M_0/q+dz(V_j/q)\equiv0\pmod q .
\]
These are at most three classes since $q\nmid36dD$ and $U$ is
squarefree. At the remaining position $q\nmid V_j$, so
$DT_{i_j}\equiv dzV_j\not\equiv0\bmod q$. Hence
$v_q(T_{i_j})=v_q(V_j)$ at all three positions.
For $q\in\mathcal B$ and for $q=p$ if $p\le k$, exclude
$q$ from $z$ and all three terms. These primes lie above $X$ and
outside $U$, so again there are at most four classes per prime.
If $q\mid D$ then $z$ is already a unit at $q$, and if $p\mid d$
then the terms are units at $p$.
The total loss in these two steps is at most $10^7(m_z/X+1)$,
using $\log U\le3\log(3N)$ and $|\mathcal B|\le5$.

For the remaining primes $X<q\le Z$ with $q\nmid dD$, exclude
divisibility by $q^2$ in any of the same four integers. Their
coefficients are units at $q$, so the cost is at most
$4(2m_z/X+Z)$. The combined loss is less than
$0.0002m_z e^{-200}$, since $X=e^{1000}$, $\log m_z>53990$
and $Z/m_z<e^{-330}$. This leaves more than
\[
             0.004m_z e^{-200}
          \ge\frac{0.004}{10368}k e^{-146200}>3 B_k
\]
choices. For each $j$ the map $z\mapsto i_j$ is injective, so at
most $3B_k$ choices meet a bad index. Fix a remaining $z$.

Let $z_d$ be the part of $|z|$ supported on primes dividing $d$.
Every $X<q\le k$ outside $\mathcal B$ with $q\nmid dpU$ divides
$M_0$ and hence cannot divide $D$. Thus $q\mid T_{i_j}$ exactly
when $q\mid z$. If it does, $q\le Z$ and both valuations are one.
The terms are units at every prime of $d$. Combining these facts
with the prescribed valuations and $|z|<k$ gives
\[
  a_{i_j}=b_*\frac{|z|}{z_d}V_j,\qquad
  X_{i_j}^p=\frac{\operatorname{sgn}(z)z_d}{Db_*}
           \left(d+\frac{M_0u_j}{zU}\right).
\]
Since $M_0\ne0$ and $h>0$, these three positive $p$-th powers
form a nonconstant arithmetic progression. Dividing the bases by
their common gcd would give a nontrivial primitive solution of
$x^p+y^p=2z^p$ with $p\ge3$, contrary to
Darmon and Merel~\cite[Main Theorem, part~1]{DM}.
\end{proof}

\section{Progressions of either sign}\label{sec:signed}

Let $n$ now be any integer with $(n,d)=1$, $d\ge1$, and assume
that all $T_i$ are nonzero. In this section put
$M=\max(|T_0|,|T_{k-1}|)$ and keep $L\ge200\,000$. Write $P$ for
the least prime exceeding $k$.

\begin{proposition}\label{prop:smooth}
For $\ell\ge2$ the product $\prod_i T_i$ can be written $by^\ell$
with $b,y$ nonzero integers and $|b|$ $k$-smooth precisely for
the $3(P-k)$ pairs $(n,d)$ given by
\begin{equation}\label{eq:signedpairs}
\begin{aligned}
 d=1:\quad &1\le n\le P-k\quad\text{or}\quad -(P-1)\le n\le-k,\\
 d=2:\quad &-(P-2)\le n\le P-2-2(k-1),\qquad n\text{ odd}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Fix a prime $p\mid\ell$. Since primes above $k$ cannot be shared,
all rough parts of the $|T_i|$ are $p$-th powers. We first show
that $M<k^2$.

\paragraph{Large absolute values.}
For terms all of one sign, reversing and negating if necessary,
this follows from Theorem~\ref{th:unrestricted}. For both signs
we describe the changes to its proof, starting with $M\ge k^2$.
Take $a_i$ to be the small part of $|T_i|$. The factorial
divisibility~\eqref{fact} is unchanged. In Lemma~\ref{groups}
discard all indices with $|T_i|\le3k$. There are at most ten,
since $(k-1)d\ge M$. The weight still exceeds $0.835k$, using
$(k-1.261k/L-10)(L+\log3)-kL+k-1$. Every positive weight
left has $|T_i|/a_i>1$. The grouping uses just the $a_i$ and
index differences.

Refine the six-term patterns by the signs of the terms, at a
cost of at most $2^6$. In \eqref{cyclic-system} replace each $b_j$
by the corresponding signed coefficient and take $x_j>0$.
The equations of the two cyclic covers, their branch points
and the good reduction argument of Lemma~\ref{lem:pattern-points}
are unchanged apart from constant signs. In the estimates for
$S$ and $W$ use absolute values. The coordinate $t$ still determines
$x_0$ in the first case and $x_0/x_1$ in the second. As
$k/(2^6L^{57})>k^{3/5}$, we again obtain~\eqref{pbound}.

We can therefore use signed $p$-th roots $X_i$, keeping the small
parts and triple coefficients positive. In Lemma~\ref{mod}
the two summands and their sum are nonzero. The discriminant,
support, irreducibility and trace calculations apply with either
sign. The counts of starts and patterns use only the positive
small parts and the index differences. Both the preliminary
sieve and the final inversion use the fact that three distinct
nonzero integer $p$-th powers cannot be in arithmetic progression,
which holds with signs by \cite[Main Theorem, part~1]{DM}.
The line argument still has $M_0\ne0$ since $M_0=0$ would give
$d=D$, $n=-C$ and $M\le2Jk<k^2$. The congruences and valuations
in Sections~\ref{denominatorsec} and~\ref{sec:inversion} are unchanged. In particular the
formula for $a_{i_j}$ uses $|z|$, and the resulting signed powers
have the same nonzero common difference as before. This is the
required contradiction.

\paragraph{Small absolute values.}
As $M<k^2$, every term is $k$-smooth in absolute value.
If they all have the same sign, make them positive by reversal
and negation if needed. Theorem~\ref{th:unrestricted} gives
$M<1.8k$, so $d=1$ and the least absolute value is below $k$.
Thus $M<P$.

Suppose both signs occur. Necessarily $d\ge2$. Remove one
maximizing index per prime as in \eqref{fact}, leaving
$m\ge k-1.001k/L$ absolute values. On either side of zero the
survivors are spaced by at least $d$. If there are $j$ survivors
on one side and $m-j$ on the other, with $0<j<m$, their product
is at least
\[
 d^{m-2}(j-1)!(m-j-1)!\ge (d/2)^{m-2}(m-2)! .
\]
The latter bound holds also if only one side survives. Thus
\[
 (m-2)\log(d/2)
 \le (k-m+1)L-\sum_{\substack{q\le k\\q\mid d}}
                          v_q((k-1)!)\log q .
\]
It follows that $\log(d/2)<1.002$, so $d\le5$. For $d=4$ or $5$,
respectively, the term at $2$ or $5$ reduces this bound by at
least $0.34$ or $0.31$, using $v_q((k-1)!)\ge k/q-2$.
Both are impossible.

For $d=3$ the two absolute endpoints sum to $3(k-1)$.
If $M\le1.79k$, both exceed $1.205k$. Their absolute values
run down to one and two in the two nonzero classes modulo three.
Thus every prime in $(k,1.205k]$ occurs as an absolute term, contradicting smoothness by \cite[(3.1)--(3.2)]{RS}.

Suppose then $M>1.79k$, and put $X=1.79k$. We show directly
that $(k,X]$ contains more than $0.2k/L$ primes in each nonzero
class modulo three. We will use
\[
            0.999x<\vartheta(x)<1.001x\qquad(k/100\le x\le 2k).
\]
These estimates follow from the same Rosser--Schoenfeld bounds,
valid down to $k/10^6$, using
$\vartheta(x)\le\pi(x)\log x$ and counting only the primes in
$(x/10^4,x]$ for the lower bound.

Let $\chi$ be the nonprincipal character modulo three and
$S(y)=\sum_{a\le y}\chi(a)$. It equals one when
$3j+1\le y<3j+2$ for some integer $j\ge0$, and zero otherwise.
Writing $\Lambda$ for the von Mangoldt function gives
\[
 \left|\sum_{b\le X}\Lambda(b)\chi(b)S(X/b)\right|
      =\left|\sum_{a\le X}\chi(a)\log a\right|\le2\log X
\]
by partial summation. Proper prime powers cost at most
$\sqrt X(\log X)^2/\log2$ in this identity. Isolating $j=0$
and bounding the intervals with $j>20$ together by
$\vartheta(X/64)$, we get
\[
 \frac1X\left|\sum_{X/2<q\le X}\chi(q)\log q\right|
 \le0.0001+\sum_{j=1}^{20}
  \left(\frac{1.001}{3j+1}-\frac{0.999}{3j+2}\right)
                      +\frac{1.001}{64}<0.118.
\]
Hence each nonzero class contributes more than
$(0.999-1.001/2-0.118)X/2>0.19X$ in logarithmic weight in
$(X/2,X]$. Removing $(X/2,k]$ costs less than $0.107k$.
Division by $\log X$ proves the claim. All primes in the class
of the larger absolute endpoint occur on that side, a contradiction.

For $d=2$ the longer side contains all positive odd integers up to
$M$ in absolute value, whence again $M<P$. This condition is
sufficient, by taking $y=1$. As $P<1.21k$ by
\cite[(3.1)--(3.2)]{RS}, the intervals in \eqref{eq:signedpairs}
give exactly these possibilities and each contains $P-k$ admissible starts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:signed}]
Take $b=1$ in Proposition~\ref{prop:smooth}.
For $d=1$ the prime terms in the interval $(0.9k,k)$ of absolute
values occur to valuation one, since $k\le M<P<1.21k$ and
the least absolute value is below $0.9k$. Thus $d=2$, with both
signs present. Let $a$ be the number of negative terms, $b=k-a$
the number of positive terms, and put $t=|a-b|$. Then
$M=k+t-1<1.21k$, so $t<0.22k$. All primes in $(0.6k,0.7k)$
occur exactly twice, since the absolute values on the shorter side
run through all odds to $k-t-1>0.7k$, and $3\cdot0.6k>M$.
Both prime intervals are nonempty by \cite[(3.1)--(3.2)]{RS}.
Consequently $\ell=2$, $a$ is even, and after cancelling matched
absolute values the product of the $t$ odd integers
\[
             k-t+1,\ k-t+3,\ \ldots,\ k+t-1
\]
is a square.

Suppose $t\ge2$. First $M\ge t^2$. For $t<e^{10}$ this follows
from $M\ge k$. Otherwise if $M<t^2$, no prime at least $t$ can
divide any of these odd integers. Such a prime would occur in
just one of them to the first power. Deleting an index of maximum
valuation at each prime below $t$ leaves at least $t-1.26t/\log t$
terms with product dividing $(t-1)!$. Thus
\[
 \log\frac{k-t+1}t
   \le\frac{0.26+1/t}{1-1.26/\log t}<0.30,
\]
impossible since $t<0.22k$.

Every integer in the list now exceeds $(t-1)^2$. Their squarefree
parts must all be distinct. Two of the form $u x^2,u y^2$ with
$x<y$ odd would differ by at least $4u(x+1)>2(t-1)$.
Let $A$ be the product of the squarefree parts. It is at least
$1\cdot3\cdots(2t-1)$. On the other hand, for an odd prime $q$
write $v=v_q((t-1)!)$. All valuations outside a maximizing index
sum to at most $v$. The removed squarefree part contributes at
most one, and $v_q(A)$ is even. Therefore $v_q(A)\le v+[v\text{
odd}]$. It follows that
\[
 A\mid B_t,\qquad
 B_t=\operatorname{odd}\!\left(
          \frac{(t-1)!}{\lfloor(t-1)/2\rfloor!}\right)^2,
\]
where $\operatorname{odd}(m)$ denotes the odd part. Indeed
$2v_q(\lfloor(t-1)/2\rfloor!)\le v$, so the exponent in $B_t$
is even and at least $v$. But $B_2=B_3=1$ and
\[
 \frac{B_{t+2}}{B_t}
   =\operatorname{odd}\!\left(\frac{t(t+1)}{\lfloor(t-1)/2\rfloor+1}
                      \right)^2
   \le(t+1)^2<(2t+1)(2t+3).
\]
This contradicts the lower bound on $A$.

If $t=0$, the condition $a=k/2$ even gives $4\mid k$ and
$n=-k+1$. If $t=1$, the unmatched factor is $k$, an odd square,
so $k\equiv1\bmod8$ and evenness forces $a=(k-1)/2$ and
$n=-k+2$. In each case the described product is indeed a square.

For the rational points take $y\ne0$ and write $x=n/d$ in lowest
terms with $d>0$. The numerator $\prod_iT_i$ and denominator $d^k$
of $y^\ell$ are coprime, so both must be $\ell$-th powers.
The odd-square family would require $2^k$ to be a square with
$k$ odd. The other family gives the two stated points. When $y=0$
we obtain the roots of the polynomial.
\end{proof}

\section{Obstructions common to several exponents}\label{sec:lists}

We return to positive $n,d$. A rough part can now be a power
for one exponent on the list and its neighbour a power for another.
Three such powers can occur in arithmetic progression. We shall
use just one exponent to find the intercept, then choose enough
denominators to produce a progression too long to be covered by
all the allowed powers together.

\subsection{Concentration of the small parts}
In part (b) fix $c_\delta=\tfrac12c_0(\delta/10)^{1/9}$, with
$c_0$ from the progression bound below.
Suppose that Theorem~\ref{th:lists} fails along a sequence with
$k\to\infty$. Set $b=b_{\PP}$, $R=|\PP|$, $T=\log L$. In part (a)
we may take $bL/k=o(T)$ and choose $B\to\infty$ with
$1+bL/k+(\log T)^2\le B=o(T)$. In part (b) take $B=T^{1-\delta}$, so
$b\le kB/L$ and $R\le\exp(c_\delta(\log T)^{1/9})$. In both cases $R=o(B)$ and $e^{O(B)}=L^{o(1)}$.
Constants may depend on the fixed list bound in (a) or on
$\delta$ in (b).

At each of the $k-b$ other positions choose one $p_i\in\PP$ with
$T_i=a_iX_i^{p_i}$. Call $p_i$ the color of $i$. We claim that
\begin{equation}\label{eq:neg}
        \sum_{i\text{ colored}}\log^+(k/a_i)\ll Rk .
\end{equation}
We apply the one-color argument of Xie~\cite[Lemma~4]{Xie}
separately to each color.
Fix a color $p$ and a small part $a\le k$. Its indices occupy
one class modulo $a$. Dividing the corresponding terms by $a$,
including the intervening terms in this class, gives an integer
progression of length at most $1+k/a$ and difference $d$. We
are counting $p$-th powers in it. For $p=2$, Bombieri, Granville
and Pintz~\cite{BGP} bound the number of squares in any nonconstant
progression of length $N$ by $O(N^{2/3}(\log(2N))^{C_0})$ for
an absolute $C_0$. For odd $p$, three indices in arithmetic
progression are impossible by \cite[Main Theorem, part~1]{DM}.
Bloom and Sisask~\cite[Theorem~1]{BloomS} give the upper bound
$O(N\exp(-c_0(\log N)^{1/9}))$ for such a set of indices.
Here $c_0>0$ is absolute. By enlarging the implied constant
the latter estimate covers squares as well. Apply it in an ambient
interval of length $\lceil1+k/a\rceil$.
Summing over $k2^{-j-1}<a\le k2^{-j}$ costs
$O(k\exp(-c j^{1/9}))$ positions per color. The weight on this
interval is at most $(j+1)\log2$, proving~\eqref{eq:neg}.

Remove the maximizing indices of \eqref{fact} from the colored
ones, leaving a set $I$ of size at least $k-b-\pi(k)$. Then
\begin{equation}\label{eq:conc}
 \sum_{i\in I}|\log(a_i/k)|\ll kB,\qquad
 E_d=\sum_{q\mid d,\,q\le k}\frac{\log q}{q}\ll B .
\end{equation}
Indeed the sum of the positive deviations plus the logarithm
of the part of $(k-1)!$ on primes dividing $d$ is bounded by
$(k-|I|)L$ plus the sum of the negative deviations in absolute
value. Use $v_q((k-1)!)\ge k/q-2$ and~\eqref{prime}.

Choose $K=e^{C_1 B}$ with $C_1$ large enough. At least $0.9k$
positions in $I$ have $k/K\le a_i\le Kk$ and $X_i>1$.
Indeed \eqref{eq:conc} bounds the tails, and $X_i=1$ here
implies $i\le K$ by $T_i\ge iM/(k-1)$.

\subsection{A frequent pattern}
Choose constants $C_3>C_2>2C_1$ so that the primes
$e^{C_2B}<q\le e^{C_3B}$ not dividing $d$ have reciprocal
sum $\lambda\ge 10$. This is possible by \eqref{rec}, since
the loss is at most $E_d/(C_2 B)$.
Let $Z_i$ count these primes dividing $T_i$.
Over all $k$ indices, the mean of $Z_i$ is $\lambda+o(1)$
and its second moment is at most $\lambda^2+\lambda+o(1)$.
Indeed one prime or two distinct primes specify one residue
class modulo their product, with total rounding error
$O(e^{2C_3B}/k)$ after averaging. By Cauchy--Schwarz more
than $0.89k$ positions have $Z_i>0$.

On the intersection of these two sets choose such a divisor $q$
and put $f=a_i/q$. Then
\[
                 k e^{-O(B)}\le f\le k/(100R).
\]
Group indices in sixes by $f$ and color. This loses at most
$5R\lfloor k/(100R)\rfloor$ positions. All indices sharing $f$
are congruent modulo $f$. We get $\gg k$ disjoint groups
\[
 i_j=i+fh_j,\qquad T_{i_j}=fb_jX_{i_j}^p,\qquad
 0=h_0<\cdots<h_5,\qquad \max_j(b_j,h_j)\le e^{O(B)} .
\]
There are $e^{O(B)}$ patterns including the color.
For $p\le k^{0.02}$, Lemma~\ref{lem:pattern-points} applies
since $e^{O(B)}<L^5$ eventually. The tuples are distinct as
their first roots exceed one and are pairwise coprime.
Thus only $o(k)$ groups have $p\le k^{0.02}$.

Among the remaining $\gg k$ groups, one pattern occurs at least
$ke^{-O(B)}$ times. Keep the first three terms of each occurrence.
By Lemma~\ref{mod} we can fix a modular class at a further
cost of a factor $e^{O(B)}$, since $W=e^{O(B)}$.
For this class we have at least $ke^{-O(B)}$ distinct pairs
$(f,i)$ satisfying~\eqref{lines} at $5\le q\le k$, $q\nmid dp_*W$,
for one $p_*>k^{0.02}$. Only this exponent enters the construction
of the intercept. The colors of the positions we shall find at
the end may be different.

\subsection{Uniformity of the intercept}
We need the following consequence of Section~\ref{sec:plane}.
There are coprime integers $C,D$, $D>0$, such that
\begin{equation}\label{eq:listalign}
 \begin{gathered}
 J=\max(D,|C|/k)\le e^{O(B)},\qquad M_0=Dn+Cd\ne0,\\
 q\mid M_0\quad\text{for every prime }\ e^{C_4 B}<q\le k,\quad q\nmid dp_* ,
 \end{gathered}
\end{equation}
where $C_4$ is a sufficiently large constant.

To check the uniformity, use the determinant in
Section~\ref{sec:determinant} with the same degree
$\lceil L^{26}\rceil$. On $L^{17}<q\le L^{40}$ no prime
divides $W$ and the weight lost to $dp_*$ is $O(B)=o(\log L)$.
The bounds \eqref{omega7}--\eqref{big} follow from
\eqref{omega} whenever $q\nmid dp_*W$.
As in Section~\ref{sec:components}, the nonlinear components
and lines with fewer than $k/L^{50}$ points cost
$O(L^{78}k^{2/3}+k/L^{24})=o(ke^{-C_5B})$ for every fixed $C_5$.
The primes $q>L^{400}$ give a common intercept as before.

For the dyadic slope intervals of Section~\ref{sec:slopes}, start
at height $H=e^{A_0B}$, with $A_0$ a sufficiently large constant.
In a band of heights $[H,2H)$ all primes in
$(H^{0.15},H^{0.45}]$ exceed $W$ and those outside $dp_*$
have weight at least $0.2\log H$ by~\eqref{eq:conc}.
If any lines remain after discarding those with fewer than
$k/H^3$ points, each loses at most $12\log H/H^{0.15}$ in weight.
The primes good for at least half the remaining lines have weight
at least $0.2\log H-24\log H/H^{0.15}$, which exceeds 65 eventually.
Thus the same subproduct and slope collision estimates discard
$O(k/H+k/H^{0.685})$ points per band. The sum is negligible
compared with the original class size for $A_0$ sufficiently large.
Only $e^{O(B)}$ slopes remain. One line carries $ke^{-O(B)}$
points, so its slope height and $J$ are $e^{O(B)}$.
The equality $M_0=0$ would give $d=D$, $n=-C$, contrary to
$M\ge k^2$. For a prime $e^{C_4B}<q\le k$ the slope denominator and $W$ are
smaller than $q$. If also $q\nmid dp_*M_0$, then this line has
at most $(1+k/q)|\Omega_q|$ points. By~\eqref{omega} this is
smaller than the size of the line for large enough $C_4$, since
$(\log q)^2/\sqrt q$ decreases and $(\log q)^2/p_*\le L^2/k^{0.02}$.
This proves~\eqref{eq:listalign}.

\subsection{Choosing a progression of denominators}
We seek an arithmetic progression of $s$ distinct positive powers.
Choose $s\ge4$ so that the power sets for the $R$ colors cannot
cover such a progression. In part (a) a sufficiently large constant
$s=s(r)$ works by the two bounds used in \eqref{eq:neg}. Take
\[
        Q=\exp(A_1B),\qquad N=Q^A
\]
with sufficiently large constants $A,A_1$. In part (b) take
\[
 s=\lceil T^{\delta/10}\rceil,\quad
 \log Q=T^{1-7\delta/10},\qquad A=T^{3\delta/10},\qquad N=Q^A .
\]
In this case the square positions number $o(s)$, while the odd
colors together account for at most
$O(Rs\exp(-c_0(\log s)^{1/9}))=o(s)$ if
$0<c_\delta<c_0(\delta/10)^{1/9}$. The constants are uniform in
the progression and the exponents. Reversing the progression is
allowed.

In both cases put
\[
 F=D\prod_{q\le s+1}q^2,\qquad
 Y=\left\lfloor\frac{N}{1000sJF}\right\rfloor .
\]
We may assume $Q>e^{C_4B}$ and $F,J\le Q$, since
$\log F=O(B+s)$ by~\eqref{prime}. Also $s\log N=o(T)$.
In (b) this follows from $\log N=T^{1-2\delta/5}$, and
$\log Y\sim\log N$. In (a) we have $Y\ge Q^{A-3}$.
We seek integers $N\le u\le2N$, $1\le v\le Y$, such that
\[
       u_j=u+jFv\quad (0\le j<s),\qquad U=\prod_{j=0}^{s-1}u_j
\]
give a squarefree $U$ coprime to $dp_*$ with all prime divisors
above $Q$. Then $U\mid M_0$ by~\eqref{eq:listalign}, since
$u_j\le3N=L^{o(1)}<k$. Also $p_*>3N$.

\paragraph{The two interval counts.}
We use a sieve through $Q$ on intervals of length $N$ or $Y$.
For at most $s$ forbidden classes per prime, never all classes,
write $\Pi$ for the product of the allowed fractions. The count
is between $0.9$ and $1.1$ times the length times $\Pi$.

For fixed $s$, use the proof of Lemma~\ref{sieve}, ending the
dyadic blocks at a fixed bound above $2s$ and using exact
inclusion--exclusion on the final bounded block. On each ordinary
block the sum of forbidden fractions is $O_s(1)$ by~\eqref{rec},
and the allowed product is bounded below in terms of $s$.
Odd orders $h_s+2j$ therefore give total relative error below
$0.01$ for large enough $h_s$, by summing
$O_s(C_s^{h_s+2j}/(h_s+2j)!)$. The moduli are at most $Q^{O_s(1)}$
since $\sum_{j\ge0}(h_s+2j)2^{-j}<\infty$.
The number of assignments for a modulus $m$ is at most
$s^{\omega(m)}\le m^{\log s/\log 2}$.
As $\Pi\gg_s(\log Q)^{-s}$, taking $A$ large in terms of $s$
makes the rounding error negligible.

In (b) the sum of forbidden fractions $\mu$ and $-\log\Pi$
are $O(s\log T)$. For the latter bound use the trivial allowed
fraction $1/q$ at $q\le2s$ and \eqref{rec} above $2s$.
Truncate inclusion--exclusion at consecutive orders near
$h=\lceil C_6s\log T\rceil$. For $C_6$ large enough,
$\mu^h/h!=o(\Pi)$. The total rounding error has logarithm
\[
 O(h\log(sQ))=O(T^{1-3\delta/5}\log T)=o(\log Y)
\]
by counting the possible prime tuples and residue assignments.
This proves both interval estimates.
For the exclusions below, note also that $s\log T=o(\log Q)$.
In (a) this follows from $B\ge(\log T)^2$, and in (b) from
$\log Q=T^{1-7\delta/10}$ and $s=O(T^{\delta/10})$.

\paragraph{Filtering the denominators.}
For each $v$, exclude $q\mid u_j$ for all $q\le Q$.
Coincidences of classes can only help. Thus we retain at least
$0.8NY P_0$ pairs, where
\[
 P_0=\prod_{q\mid F}(1-1/q)
       \prod_{\substack{q\le Q\\q\nmid F}}(1-s/q).
\]
To remove hits at primes $q>Q$ dividing $d$, first fix a position
$j$ and the value $w=u_j\le3N$. For $w=q$ there are
$O(N/\log N)$ possible values. Otherwise $w/q>Q$ has no prime
factor at most $Q$. Apply \eqref{rough-sieve} to the integers up to
$x=3N/q>Q$ with difference one and $V=\min(Q,x^{1/10})$.
Since $\log V\ge(\log Q)/10$ and $V^4\le x^{2/5}$, there are
$O(N/(q\log Q))$ possibilities with an absolute constant. Hence all such
$w$ together number
\[
         O\left(\frac N{\log N}+\frac{NE_d}{(\log Q)^2}\right).
\]
For a fixed $w$, sieve $v$ using the remaining $s-1$ entries.
At every prime up to $Q$ outside $F$ these exclude exactly $s-1$
classes, since $w$ is a unit and the nonzero offsets are distinct
modulo the prime. The number of choices is at most $1.1Y P_2$,
where
\[
 P_2=\prod_{\substack{q\le Q\\q\nmid F}}\big(1-(s-1)/q\big).
\]
The cancellation that permits a growing $s$ is
\[
 \frac{P_2}{P_0}\prod_{q\le Q}(1-1/q)
 \le\prod_{m=s+1}^{\infty}\frac{(m-1)(m-s+1)}{m(m-s)}=s .
\]
Indeed the ratio on the left is the subproduct over primes
$q\le Q$ outside $F$. Each factor exceeds one and the product
through $m=H$ is $s(H-s+1)/H$. It follows by Mertens' theorem
that the loss over all $s$ positions, relative to $NY P_0$, is
\[
                  O(s^2/A+s^2 E_d/\log Q).
\]
In (a) choose first $A$ and then $A_1$ large enough that this is
below $0.2$. In (b) it is $O(T^{-\delta/10})=o(1)$.

Square divisors at primes above $Q$ in individual entries cost
$O(sY(N/Q+\sqrt N))$ pairs. A prime above $Q$ common to two
entries divides both $u$ and $v$, costing $O(NY/Q)$ pairs in
total by summing over these primes. These losses are $o(NY P_0)$
by the preceding lower bounds for the sieve products. This
proves the existence of the required $u,v$.

\subsection{Recovering the powers}
Put $V_j=U/u_j$. Take $zV_0$ inside $[-C,Dk-C]$ at distance
between $Dk/16$ and $Dk/8$ from its endpoint of larger absolute
value. Then $0<|z|\le2Jk/N^{s-1}<k$, and
\[
 |zV_j-zV_0|\le 2Jk\,sFY/N<Dk/32 .
\]
Thus $i_j=(zV_j+C)/D$ will be valid indices if integral.
For each prime $q\le s+1$ choose $i_*$ modulo $q^2$ with
$q\nmid Di_*-C$ and $q^2\nmid T_{i_*}$. These conditions exclude
at most $q+1<q^2$ classes, using $(C,D)=(n,d)=1$.
Combine the choices and impose
\[
                 z u^{s-1}\equiv Di_*-C\pmod F .
\]
As $V_j\equiv u^{s-1}\pmod F$, all $i_j$ are integral and
agree with $i_*$ modulo each of these squares. Their terms have
the same part $b_*$ supported on primes at most $s+1$. Moreover
$z$ is a unit there and at all primes dividing $D$.
Writing $z=z_0+Ft$ gives an interval of
\[
 m\gg\frac{k}{V_0\prod_{q\le s+1}q^2}\ge k\exp(-o(T))
\]
values of $t$, since $\log U\le s\log(3N)=o(T)$.

At $s+1<q\le Q$ forbid $q$ in $z$ and in the $s$ terms.
At most $s+1$ classes of $t$ are excluded. Indeed primes dividing
$d$ divide no term, and even for $q\mid D$ the coefficient
$(F/D)V_j$ of $t$ in $i_j$ is a unit.
At each $q\mid U$, exclude $q\mid z$ and
\[
                 M_0/q+dz(V_j/q)\equiv0\pmod q
                        \qquad(q\mid V_j).
\]
This excludes at most $s$ classes. The remaining term, with
$q\nmid V_j$, is a unit at $q$. The product of the allowed
fractions is at least $\exp(-O(s\log T))$, by the preceding
estimate for $-\log\Pi$ with $s+1$ in place of $s$.
The loss in its logarithm from primes of $U$ is
$O(s\log U/(Q\log Q))=o(1)$. The period of the conditions
divides $U\prod_{q\le Q}q=\exp(O(Q+\log U))=k^{o(1)}$,
as $Q=L^{o(1)}$. Thus counting complete periods suffices.

For $Q<q\le k$ outside $dp_*U$ forbid $q^2$ in $z$ and all terms.
This costs $O((s+1)(m/Q+\pi(k)))$ choices.
If $p_*\le k$ forbid divisibility by $p_*$ in the same integers,
at cost $O((s+1)(m/p_*+1))$. Finally discard the at most $sb$
choices meeting an uncolored index, by injectivity for each $j$.
These costs are negligible. Indeed $s\log T=o(\log Q)$, and
$m\exp(-O(s\log T))\ge k\exp(-o(T))$, whereas
$s\pi(k)+sb\le k\exp(-T+o(T))$.

For a surviving $z$, each prime $Q<q\le k$ outside $dp_*U$ divides
$M_0$ by \eqref{eq:listalign}. It divides $T_{i_j}$ exactly when
it divides $z$, and then both valuations are one. For $q\mid U$ our exclusions give
$v_q(T_{i_j})=v_q(V_j)$. Thus, as in Section~\ref{sec:inversion},
$a_{i_j}=b_*(|z|/z_d)V_j$, where $z_d$ is the part of $|z|$
supported on primes dividing $d$. It follows that
\[
 X_{i_j}^{p_{i_j}}=\frac{\operatorname{sgn}(z)z_d}{Db_*}
              \left(d+\frac{M_0u_j}{zU}\right).
\]
We have a nonconstant progression of $s$ positive integers
covered by the allowed powers, contrary to the choice of $s$.
This proves Theorem~\ref{th:lists}.

\section{A positive proportion of common obstructions}\label{sec:pairs}

Suppose that $d$ is at most a fixed power of $k$. An elementary
argument now suffices. If common obstructions are scarce, we can
form many disjoint pairs with a shared exponent and small coefficients.
Two comparable pairs of the same type give a nonzero determinant
of absolute value less than $d$. Their ratios must therefore be
distinct modulo $d$. The equation for a pair fixes the $p$-th
power of the ratio, so a bound on the kernel of the power map
bounds the number of pairs.

For a prime $p$ put
\[
 K_p(d)=\#\{z\in(\mathbb Z/d\mathbb Z)^\times:z^p=1\},\qquad K_p(1)=1 .
\]
We prove Theorem~\ref{th:pairs} under the more general assumption
\begin{equation}\label{kernel}
 \text{for each }p\in\PP,\qquad K_p(d)\le k^{1/2}
                   \quad\text{or}\quad d\le k^{p-3}.
\end{equation}
For prime $d$ we have $K_p(d)\le p$ by the polynomial root bound
over a field. Now suppose $d\le k^D$. All $p\ge D+3$
satisfy the second inequality. For the remaining bounded primes
the unit groups modulo prime powers give $K_p(d)\le 2p^{\omega(d)}$,
where $\omega$ counts distinct prime factors. The factor $2$ covers
the noncyclic group at powers of $2$. Since $\omega(d)!\le d$, this
bound is $k^{o_D(1)}$ uniformly over the finitely many primes $p<D+3$.
All estimates below are uniform in the starting term and in the primes
on the list.

\subsection{Creating pairs}

Choose one index $j_q$ of maximal valuation at every prime
$q\le k$ dividing the product. By the argument for \eqref{fact},
the product of the remaining small parts divides
$\prod_{q\le k,\,q\nmid d}q^{v_q((k-1)!)}$ (compare \cite[Lemma~3.2]{Pratt}).

Assume $M\ge k^2$ and $b_{\PP}\le\eta k/4$. Delete the obstructed
indices and the chosen maxima, selected before any deletions. Each
remaining $i\in I$ admits a choice $p_i\in\PP$ with $R_i=X_i^{p_i}$.
Put
\[
 B=k^\eta,\quad H=k^{1/20},\quad U=k^{1/100},\quad
 E=\sum_{\substack{q\mid d\\q\le U}}\frac{\log q}{q-1}.
\]
We give index $i$ weight $\log(Bk/a_i)$ if $a_i\le Bk$ and $X_i>1$,
and weight zero otherwise. Their total weight is at least
\begin{equation}\label{weight}
                              k(\eta L/2+E)
\end{equation}
for large $k$. Indeed, by \eqref{fact} the signed sum before truncation
is at least
\[
 (k-\eta k/4-\pi(k))(1+\eta)L-\log((k-1)!)
       +\sum_{\substack{q\mid d\\q\le U}} v_q((k-1)!)\log q.
\]
The last sum is $kE+O(UL)$ by Legendre's formula.
Removing negative weights can only help. If $X_i=1$ and $a_i\le Bk$,
then $iM/(k-1)\le T_i\le Bk$, so at most $B+1$ nonnegative weights
are lost. Now use $\pi(k)=O(k/L)$ and $\log((k-1)!)\le kL$.

\begin{lemma}\label{lem:pairs}
Among the positive-weight indices one can form $\gg_\eta k$ disjoint
pairs $i<j$ with $p_i=p_j=p$ and a common divisor $f\mid(a_i,a_j)$
such that
\[
   1\le h=(j-i)/f\le H,\qquad
   b=a_i/f\le BH,\qquad b'=a_j/f\le BH .
\]
\end{lemma}

\begin{proof}
Any common divisor $f$ of $a_i,a_j$ divides $j-i$. We choose $f$
so that the two quotients are small, and then control the gap.

For $a_i\le k/H$ take $f=a_i$. For each $f$,
partition $[0,k)$ into half-open intervals of length $fH$, truncating
the last. In each interval pair indices with this $f$ and the same
$p_i$, leaving at most one per group. The number left is at most
\[
 k^\eta\sum_{f\le k/H}(1+k/(fH))=o(k).
\]
For $a_i>k/H$ take the least divisor $f$ of $a_i$ exceeding $k/H$.
Then $a_i/f\le BH$. For $f\le k^{1-2\eta}$ pair by $(f,p_i)$.
The gap bound is automatic since $fH>k$. This leaves at most $k^{1-\eta}$ indices. Together these
losses have weight $o(kL)$.

It remains to bound the weight of the indices with $f>k^{1-2\eta}$. In fact $f$
has no prime divisor at most $U$, since dividing by such a prime
would leave a smaller divisor at least
$f/U>k^{1-2\eta-1/100}>k/H$. Thus $a_i=bf$ with
$b\le R=k^{3\eta}$ and $(b,d)=1$. The quotient $T_i/b=fX_i^{p_i}$
has no prime factor at most $U$, since the prime factors of $X_i$
exceed $k$. Each omitted weight is at most $3\eta L$.

For fixed $b$, the indices for which $b\mid T_i$ occupy one residue
class modulo $b$ and the quotients run in a progression of difference
$d$ and length $N\le k/b+1$. Put $P=\prod_{q\mid d,\,q\le U}(1-1/q)^{-1}$.
By \eqref{rough-sieve} with $V=U$, at most
\begin{equation}\label{pair-sieve}
                    NP/\log U+U^4
\end{equation}
of these quotients have no prime factor at most $U$.

The sieve loses a factor $P$ when many small primes divide $d$.
We recover this factor by summing only over $b$ coprime to $d$.
Give mass
$1/(Pu)$ to each positive $u$ supported on primes $q\mid d$, $q\le U$.
This probability distribution has mean $E$ for $\log u$. At least
half its mass lies on $u\le e^{2E}$, also when $E=0$. The integers
$bu$ with $(b,d)=1$ have unique such factorizations. Summing their
reciprocals gives
\[
 P\sum_{\substack{b\le R\\(b,d)=1}}\frac1b\le 2(1+\log R+2E).
\]
Indeed, the restricted sum over $u$ is at least $P/2$, while all
products $bu$ in this sum are at most $R e^{2E}$. The error in
\eqref{pair-sieve} is uniform in $b$ and sums to $O(RU^4)$. Using $N\le2k/b$
now bounds the omitted weight by
\[
 3\eta L\left(\frac{4k(1+3\eta L+2E)}{\log U}+O(RU^4)\right).
\]
After division by $k$ this is
$1200\eta+3600\eta^2 L+2400\eta E+o(1)$, since $RU^4 L=o(k)$.
For $\eta=10^{-6}$ the result is less than $(\eta L+E)/10$
for sufficiently large $k$.
The last count incurs no factor $|\PP|$. Subtracting all the
discarded weight from \eqref{weight} leaves at least
$\eta kL/3$ for large $k$. Each pair carries at most $2(1+\eta)L$,
so we have at least $\eta k/(6(1+\eta))$ disjoint pairs.
\end{proof}

\subsection{Separating pairs modulo the difference}

\begin{proof}[Proof of Theorem~\ref{th:pairs}]
Each pair supplied by Lemma~\ref{lem:pairs} gives
\begin{equation}\label{paireq}
                   b'Y^p-bX^p=hd,\qquad X=X_i,\quad Y=X_j .
\end{equation}
Both roots exceed $k$. The roots and $b,b'$ are units modulo $d$,
since they divide terms coprime to $d$. Roots from different
indices are coprime, since a prime above $k$ can occur only once
among the terms. There are at most $k^\eta(BH)^2H$ patterns
$(p,b,b',h)$.

Discard the one possible pair containing index zero. For each
pattern, group $X$ into intervals of ratio $1+1/(10H)$. Only
$O(HL)$ intervals are needed since
$M/((k-1)Bk)\le X^p\le M$ for $i\ge1$. Two pairs in the same
interval give distinct first roots by coprimality. Write their
solutions as $(X,Y)$ and $(X',Y')$ with $X'>X$. Eliminating
$b$ from \eqref{paireq} yields
\[
 (X'Y)^p-(XY')^p=\frac{hd}{b'}(X'^p-X^p)>0 .
\]
Thus $m=X'Y-XY'$ is a positive integer. Factoring the left side and
keeping its largest summand after division by $m$ gives
\begin{equation}\label{det}
 m\le\frac{hdX'}{b'Y^{p-1}}\left(1-(X/X')^p\right)
 \le 2hd\,k^{2-p}\left(1-(X/X')^p\right).
\end{equation}
Indeed $X'/X\le2$ and \eqref{paireq} gives $X/Y<(b'/b)^{1/p}$.
Thus $X'/(b'Y)\le2$ since $b,b'\ge1$.
For $p\ge3$ this gives $m\le 2Hd/k<d$. For $p=2$,
$1-(X/X')^2\le2(X'/X-1)\le2/(10H)$, so $m\le2d/5<d$.

If $d\le k^{p-3}$, then \eqref{det} gives $m\le2H/k<1$, so
there is at most one pair in the interval. Otherwise the classes
$X/Y\bmod d$ are all distinct, since equality would give $d\mid m$.
They solve $z^p=b'/b\bmod d$ in the unit group. Each nonempty fiber
of the power map has $K_p(d)$ elements. In both cases the number
of pairs per interval is bounded by
\[
 \kappa_p=
 \begin{cases}
 1,&d\le k^{p-3},\\
 K_p(d),&d>k^{p-3},
 \end{cases}
 \qquad \kappa_p\le k^{1/2}\quad\text{by \eqref{kernel}}.
\]
Consequently the total number of pairs is
\[
 O\big(1+k^\eta(BH)^2H\cdot HL\cdot k^{1/2}\big)
             =O(k^{\,1/2+3\eta+4/20}L)=o(k),
\]
contradicting Lemma~\ref{lem:pairs}.
\end{proof}

Recall that $s_1$ counts positions at which some prime above $k$
occurs to the first power.

\begin{proof}[Proof of Corollary~\ref{cor:one}]
Apply Theorem~\ref{th:pairs} to $\{2,3\}$, with $D=5$, since
$d<M/(k-1)\le Ak^5/(k-1)\le k^5$ for large $k$. If an index counted by $b_{\{2,3\}}$
is missed by $s_1$, its rough part is neither a square nor a cube and
each of its prime exponents is at least two. It has at least five
prime factors with multiplicity, since the only partitions of $2,3,4$
without a part $1$ are $2,3,4,2+2$. Its least prime factor $q>k$ satisfies
$q^5\le R_i\le T_i\le Ak^5$. Distinct indices give distinct primes
in $(k,A^{1/5}k]$. This costs $O_A(k/L)<\eta k/8$ indices for large $k$.
\end{proof}

\section{Exact minima and near equality}\label{sec:extrema}

We now minimize over all coprime positive $n,d$ in each of four
domains. Recall that $L=\log k$, $T=\log L$ and $\eta=10^{-6}$.
The constants $r,D,A$ and $\delta$ are fixed as in the introduction.
In the first three rows of Table~\ref{tab:domains} choose any admissible list
$\PP=\PP_k$ before minimizing. All conclusions are uniform in this
choice.

\begin{table}[!ht]
\centering
\caption{Domains for Theorems~\ref{th:race} and~\ref{th:stability}.
The last column gives the unconditional range in
Theorem~\ref{th:stability}.}\label{tab:domains}
\begin{tabular}{@{}ccll@{}}
\toprule
Domain & Count $C$ & Restrictions & Range of $\log Z$\\
\midrule
(I) & $b_{\PP}$ & $1\le|\PP|\le r$ & $o(T)$\\
(II) & $b_{\PP}$ & $1\le|\PP|\le\exp(c_\delta(\log T)^{1/9})$ & $o(T^{1-\delta})$\\
(III) & $b_{\PP}$ & $d\le k^D$, \quad $1\le|\PP|\le k^\eta$ & $o(\sqrt L)$\\
(IV) & $s_1$ & $M\le Ak^5$ & $o(\sqrt L)$\\
\bottomrule
\end{tabular}
\end{table}

Without any lower bound on $M$ or $d$ the progression $1,\ldots,k$
gives $C=0$. This explains the lower bounds on the difference
in the next theorem.

At difference three, a prime $k<q\le3k/2$ contributes to both
starting classes $j=1,2$, as $q$ in one and $2q$ in the other.
Larger primes decide between the two classes. Write $\pi_j(x)$ for
the number of primes up to $x$ congruent to $j$ modulo $3$ and set
\[
 S(k)=\pi(3k/2)-\pi(k),\qquad B_j(k)=\pi_j(3k)-\pi_j(3k/2),
 \qquad A_j(k)=S(k)+B_j(k).
\]
Write $P_2(k)$ for the first prime above $2k$ and $P_{3,j}(k)$ for
the least integer above $3k$ congruent to $j$ modulo $3$ which is
prime or twice a prime.

\begin{theorem}[Exact minima]\label{th:race}
In each of the four domains the following hold for all sufficiently large $k$.
\begin{enumerate}
\item[(a)] Among $d\ge2$ the minimum of $C$ is $\pi(2k)-\pi(k)$.
Equality holds precisely when $d=2$ and $M<P_2(k)$.
\item[(b)] Among $d\ge3$ the minimum is $\min(A_1(k),A_2(k))\sim
5k/(4L)$. The minimizers have $d=3$, $n\equiv j\bmod 3$ and
$M<P_{3,j}(k)$, where $j$ runs over the classes
attaining the minimum, including both classes in a tie.
\end{enumerate}
Moreover,
\[
 \limsup_{k\to\infty}\frac{L}{\sqrt k}(A_1(k)-A_2(k))=+\infty,
 \qquad
 \liminf_{k\to\infty}\frac{L}{\sqrt k}(A_1(k)-A_2(k))=-\infty.
\]
\end{theorem}

For a single prime $p\le ck$, Xie~\cite[Theorem~1]{Xie} already
proved the minimum in (a) and exhibited the progression of odd
integers. His argument also reduces low heights to small differences.
For any single prime $p$, the same minimum in (a) also follows
from Xu~\cite[Theorem~1.2]{Xu} and Laishram and
Shorey~\cite[Theorem~1]{LS04}. Indeed, if $b_{\{p\}}\le2k/L$,
delete exactly those obstructions. The remaining product is a
$k$-smooth multiple of a $p$-th power, so Xu's theorem makes
every remaining term $k$-smooth. Thus $b_{\{p\}}$ counts all
terms having a prime divisor above $k$, and the cited lower bound
applies. For $b_{\{p\}}>2k/L$ the bound follows from the prime
number theorem. This reasoning does not control the intersection
for several exponents.

Table~\ref{tab:race} illustrates part (b). At $k=14$, for example,
the primes $17$ and $19$ account for the terms $19,34$ at start $1$
and $17,38$ at start $2$. The primes above $21$ are $31,37$ in the
first progression and $23,29,41$ in the second.

\begin{table}[!ht]
\centering
\caption{Counts at the two least positive starts for $d=3$.
The smaller total is in bold and $\Delta_k=L(A_1-A_2)/\sqrt{k}$
is rounded to two decimals. The last column gives the count for
$n=1$, $d=2$.}\label{tab:race}
\setlength{\tabcolsep}{5pt}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$k$ & $S(k)$ & $B_1(k)$ & $B_2(k)$ & $A_1(k)$ & $A_2(k)$ &
 $\Delta_k$ & $\pi(2k)-\pi(k)$\\
\midrule
$14$          & $2$       & $2$        & $3$        & $\mathbf{4}$       & $5$               & $-0.71$ & $3$\\
$1\,000$      & $71$      & $92$       & $99$       & $\mathbf{163}$     & $170$             & $-1.53$ & $135$\\
$2\,000$      & $127$     & $177$      & $176$      & $304$              & $\mathbf{303}$    & $0.17$  & $247$\\
$10\,000$     & $525$     & $745$      & $746$      & $\mathbf{1\,270}$  & $1\,271$          & $-0.09$ & $1\,033$\\
$100\,000$    & $4\,256$  & $6\,064$   & $6\,085$   & $\mathbf{10\,320}$ & $10\,341$         & $-0.76$ & $8\,392$\\
$1\,000\,000$ & $35\,657$ & $51\,328$  & $51\,333$  & $\mathbf{86\,985}$ & $86\,990$         & $-0.07$ & $70\,435$\\
\bottomrule
\end{tabular}
\end{table}

For every $d\ge2$, deleting fewer than $\pi(2k)-\pi(k)$ terms
therefore leaves a product that is no perfect power, once $k$ is
large enough. Indeed, if the remaining product were an
$e$-th power with $e\ge2$, we could apply (a) to $\PP=\{p\}$ for
any prime $p\mid e$.
The simultaneous assertion goes further. It identifies a common set
of indices that must be deleted whichever $p$ on a given list is chosen.

The restriction to large $k$ matters. At $k=10$ the progression
$1,4,\ldots,28$ has just three counted terms, $13,19,22$, whereas
$\pi(20)-\pi(10)=4$. This is among the exceptions
in~\cite[Theorem~1]{LS04}. We give no explicit threshold for these
minima. The cutoff in Theorem~\ref{th:main} concerns the full product.

\subsection{A lower bound on the last term}
Now allow $d=1$ and impose $M\ge kZ$ with $Z=Z(k)\to\infty$. Put
\[
 \D(d)=\sum_{\substack{q\mid d\\q\ {\rm prime}}}\frac{\log q}{q-1},
 \qquad
 m_k(Z)=\min_{M\ge kZ}\frac{L}{k}C ,
\]
where the minimum is in the chosen domain. Write $\gamma$ for Euler's
constant.

\begin{theorem}[Stability]\label{th:stability}
Let $Z=Z(k)\to\infty$ with $\log Z$ in the range specified in
Table~\ref{tab:domains}. Then
\begin{equation}\label{minimum}
 m_k(Z)=\log Z+\gamma-1-\frac{(\log Z)^2}{2L}+o(1).
\end{equation}
For any sequence in the chosen domain with $M\ge kZ$,
the difference $LC/k-m_k(Z)$
tends to zero if and only if
\begin{equation}\label{stability}
 d/Z\longrightarrow1,\qquad n/(kZ)\longrightarrow0,\qquad
 \D(d)\longrightarrow0 .
\end{equation}
For each fixed $\lambda\ge0$ and every such $Z$, there are progressions
satisfying the first two limits for which the least prime factor of $d$
tends to infinity and $LC/k-m_k(Z)\to\lambda$.

In (III) and (IV) all these conclusions extend to
$\log Z\le a\sqrt L$ for a sufficiently small absolute $a>0$
under the following hypothesis. There is an absolute $c_*>0$
such that
\begin{equation}\label{zf}
 (1-\beta)\log f\ge c_*
\end{equation}
for every real zero $\beta\in(0,1)$ of a primitive real Dirichlet
$L$-function of conductor $f\ge3$.
\end{theorem}

Thus one cannot replace $\D(d)\to0$ by the condition that the
least prime divisor of $d$ tends to infinity. Many large prime
divisors, each contributing little to $\D(d)$, can together account
for the entire excess.

The bound \eqref{zf} is the subject of the preprint~\cite{OAI}.
Banks~\cite[Theorem~1.1]{Banks} gives an account with explicit
constants. See also Kerr~\cite{Kerr} and Green~\cite{Green}
for other arguments, and Granville~\cite{Granville} for consequences.
We state the boundary case explicitly under \eqref{zf}.
For $\log Z=o(\sqrt L)$ the quadratic term in \eqref{minimum} is $o(1)$.
Appendix~\ref{app:exc} treats this range even in the presence of an
exceptional zero. At the boundary the quadratic term can no longer be dropped.
Theorems~\ref{th:pairs} and~\ref{th:race} use neither zero exclusion
nor any conjecture on Diophantine equations. In a separate
comparison, Proposition~\ref{abc} assumes $abc$ to extend both
extremal theorems to $s_1$ at arbitrary height and to lists of any size.

\subsection{Proof of the exact minima}

\begin{lemma}\label{loc}
Suppose $LC/k$ is $o(T)$ in (I), $o(T^{1-\delta})$ in (II), or
$O(\sqrt L)$ in (III) or (IV). Then $M<k^2$ for large $k$.
Writing $z=\log(M/k)$, we then have
\begin{equation}\label{locineq}
                   \frac{LC}{k}\ge\frac{Lz}{L+z}-O(1).
\end{equation}
In particular, $LC/k=O(1)$ forces $M=O(k)$. If $Z\to\infty$ is in the stated
stability range and $LC/k\le\log Z+O(1)$, then $M=O(kZ)$.
\end{lemma}
\begin{proof}
For $M\ge k^2$, Theorem~\ref{th:lists} gives $LC/k\gg_r T$ in (I)
and $LC/k>T^{1-\delta}$ in (II). In (III) and (IV),
Theorem~\ref{th:pairs} and Corollary~\ref{cor:one} give $LC/k\gg L$. Below $k^2$ every term that is not $k$-smooth is uniquely
$mq$ with $q>k$ prime, and is counted in either case. Remove the
$C$ such terms, the maxima used in \eqref{fact}, and index zero.
The surviving terms have product dividing $(k-1)!$. Using
$T_i\ge iM/(k-1)$ and $\sum_{i=1}^{k-1}\log((k-1)/i)\le k$ gives
\[
       (k-C-\pi(k)-1)\log M\le\log((k-1)!)+k .
\]
This proves \eqref{locineq}. If $Lz/(L+z)\le y=O(\sqrt L)$ then
$z\le y/(1-y/L)=y+O(1)$, giving the last two assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:race}]
The starts $n=1$ at $d=2,3$ give $C=O(k/L)$, since $M\le3k$ and
each index counted uses a different prime. By Lemma~\ref{loc}, on a
sequence of minimizers we have $M=O(k)$. Thus $d<M/(k-1)=O(1)$
and $n/k$ is bounded. We may pass to a subsequence with $d$ fixed,
$n$ in a fixed class modulo $d$, and $n/k\to v\ge0$.

In $T_i=mq$ we have $(m,d)=1$, $q\equiv nm^{-1}\bmod d$, and
$n/m\le q\le M/m$ with $q>k$. There are boundedly many possible
$m$. By the prime number theorem for each fixed progression,
\begin{equation}\label{fd}
 \frac{LC}{k}\ \longrightarrow\ F_d(v)=
 \frac1{\ph(d)}\sum_{\substack{m\ge1\\(m,d)=1}}
                    \frac{(v+d-\max(v,m))_+}{m},
\end{equation}
where $x_+=\max(x,0)$. Each summand is nondecreasing and the
$m=1$ term increases strictly up to $v=1$. In particular
$F_d(v)>F_d(0)$ for every $v>0$. Now $F_2(0)=1$ and
$F_3(0)=5/4$. For even $d\ge4$ the first term alone gives at least
$(d-1)/\ph(d)\ge3/2$. For odd $d\ge5$ the first two give at least
$1+(d-2)/(2(d-1))\ge11/8$. By \eqref{fd} applied to the
two starts $n=1$, our limiting minimum is at most 1 in (a) and
$5/4$ in (b). If a different step minimized infinitely often, the
subsequence just constructed would exceed the corresponding upper
bound. Likewise $v>0$ is impossible even at the winning step, by
strict increase of the first summand up to 1. Thus every minimizer
eventually has $d=2$ in (a) or $d=3$ in (b), with $n=o(k)$. It
remains to decide exactly which of these small starts give equality.

For $d=2$ and $n<k$ only prime terms can be counted, since all terms
are odd and $M<3k$. All primes in $(k,2k]$ occur. The first extra
one is $P_2(k)$. Conversely $M<P_2(k)$ implies $n<k$ for large $k$
by the prime number theorem.

For $d=3$, start first at $j=1,2$. The terms counted are the primes
in $(k,3k]$ of class $j$ and the doubles of primes in $(k,3k/2]$
of class $3-j$. This gives $A_j(k)$ exactly. Shifting the start
within its class up to a value below $k$ removes only terms at most
$k$. The new terms are below $4k$ and prime to 3, so a cofactor
can only be 1 or 2. The first addition is at $P_{3,j}(k)$.
Since $P_{3,j}(k)=3k+o(k)$ by the prime number theorem in each
class, the endpoint test again implies $n<k$.

The contributions from $(k,3k/2]$ cancel, as in
Table~\ref{tab:race}.
Writing $E_3(x)=\pi_1(x)-\pi_2(x)$, we obtain
\begin{equation}\label{identity}
                 A_1(k)-A_2(k)=E_3(3k)-E_3(3k/2).
\end{equation}
Knapowski and Tur\'an~\cite[(1.2)]{KT} include $3$ among the moduli
for which Haselgrove's condition is known. Their
Theorem~5.1 therefore gives unconditionally that
$E_3(x)\log x/\sqrt x$ is unbounded in both directions as $x\to\infty$.
If the normalized difference in \eqref{identity} were eventually
bounded above, taking $k=\lfloor x/3\rfloor$ would give
$E_3(x)-E_3(x/2)\le C_0\sqrt x/\log x$ for large $x$, with bounded
rounding loss. Fix $x_0>2$ beyond which this
inequality holds. For $x_j=x/2^j$, let $J$ be the first index with
$x_J<x_0$. Telescoping gives
\[
 E_3(x)\le O_{x_0}(1)+C_0\sum_{0\le j<J}
                    \frac{\sqrt{x_j}}{\log x_j}.
\]
The terms with $x_j\ge\sqrt x$ sum to $O(\sqrt x/\log x)$.
For $x_0\le x_j<\sqrt x$ the first numerator is at most $x^{1/4}$
and the rest decrease geometrically, giving $O_{x_0}(x^{1/4})$.
This contradicts the positive oscillations. Apply the same argument
to $-E_3$ for the other sign.
\end{proof}

\subsection{Deletions without a multiplier}

For positive coprime $n,d$ with $d\ge2$, if deleting the terms
indexed by $I$ leaves a perfect power, then
\[
                    |I|\ge (4/3-o(1))\,k/L .
\]
This is a lower bound. We do not claim that $4/3$ is optimal.

Indeed, suppose $L|I|/k\le4/3-\varepsilon$ along a sequence
with $k\to\infty$ and fixed $\varepsilon>0$. Choose a prime divisor
$p$ of the exponent at each length. Since $b_{\{p\}}\le|I|$,
Lemma~\ref{loc} in domain (I) gives $M=O(k)$. Passing to a
subsequence as in the proof of Theorem~\ref{th:race}, we have
$d$ fixed, $n/k\to v$ and $F_d(v)\le4/3-\varepsilon$.
By \eqref{fd}, only $d=2,3$ are possible.

For $d=2$, the first summand gives $1+\min(v,1)\le F_2(v)$,
so $v<1/3$. Eventually $n<M/3$. Each prime $M/3<q\le M$
occurs as a term and divides no other term, since all terms
are odd. All these primes must be deleted. Their number times
$L/k$ tends to $2(2+v)/3\ge4/3$.

For $d=3$, the increase in the first summand gives
$F_3(v)\ge5/4+\min(v,1)/2$, so $v<1/6$. For large $k$ we have
$n<0.8k$ and $M<3.2k$. For each prime $0.8k<q<0.9k$ exactly
one of $q,2q$ is a term, according to the residue of $n$ modulo
three. No other multiple occurs, since $3q$ is divisible by
three and $4q>M$. These distinct terms must be deleted and
their rough parts are one. They therefore cost an additional
$(1/10+o(1))k/L$ deletions beyond $b_{\{p\}}$. As
$5/4+1/10>4/3$, this too is a contradiction.

\section{The cofactor sum}

To locate the minimum under a growing height constraint, we need
an additive error of $o(1)$ after normalization. Write
\[
 W=d+n/k,\qquad u=n/(kd),\qquad V=\log W,\qquad
 G(u)=u\log(1+1/u),\quad G(0)=0 .
\]
Thus $n=k(W-d)$ and $M=kW-d$.

\begin{proposition}\label{prop:local}
Uniformly for $W\to\infty$ and $V=o(\sqrt L)$, and also for
$V\le2a\sqrt L$ with $a>0$ sufficiently small under the zero-free
bound of Theorem~\ref{th:stability},
\begin{equation}\label{expansion}
 \frac{LC}{k}
 =V+\gamma-1+\D(d)+G(u)-\frac{V^2}{2L}+o(1).
\end{equation}
\end{proposition}

Here $M<k^2$ for large $k$, so both counts agree. Define
\[
 \rho_d=\frac d{\ph(d)},\qquad
 w_m=\frac1m\min\{1,(W-m)/d\}\quad(1\le m\le W).
\]
Given $m$ coprime to $d$, count the primes in the class $nm^{-1}$
modulo $d$ and in the interval
\[
           I_m=\left[k\max\{1,(W-d)/m\},\,kW/m\right).
\]
For $d=1$ impose no congruence. Exclude $k$ whenever it is the lower
endpoint.
Indeed, the upper endpoint comes from $n+kd$, the next term after
the progression. The interval has length $kdw_m$ and the total
cost of all endpoint conventions is $O(W)$ before normalization.

\begin{lemma}\label{mom}
Uniformly for $d\le W$ as $W\to\infty$,
\begin{align}
 S_0&=\rho_d\sum_{\substack{m\le W\\(m,d)=1}}w_m
       =V+\gamma-1+\D(d)+G(u)+o(1),\label{m0}\\
 S_1&=\rho_d\sum_{\substack{m\le W\\(m,d)=1}}w_m\log(W/m)
       =\tfrac12 V^2+o(V^2).\label{m1}
\end{align}
\end{lemma}

\begin{proof}
We use the elementary bounds $\rho_d\ll\log(2V)$ and
$\D(d)\ll\log(2V)$ for large $V$. Split primes dividing $d$ at $V$.
The smaller primes are handled by Mertens' estimates, and the larger
by $\sum_{q\mid d}\log q\le V$. By M\"obius inversion, for $x\ge d$,
\begin{equation}\label{harm}
 \rho_d\sum_{\substack{m\le x\\(m,d)=1}}\frac1m
 =\log x+\gamma+\D(d)+O(\rho_d\tau(d)/x),
\end{equation}
where $\tau$ counts positive divisors. Indeed the constant from
$-\sum_{e\mid d}\mu(e)\log(e)/e$ is $\D(d)/\rho_d$.
At $x=W$ the error is $o(1)$ by $\tau(d)\le2\sqrt d$.

The correction subtracted from the left side of \eqref{harm}
at $x=W$ to obtain $S_0$ equals
\[
 R=\frac1{\ph(d)}\sum_{\substack{W-d<m\le W\\(m,d)=1}}
                        \left(1-\frac{W-d}{m}\right).
\]
There are exactly $\ph(d)$ summands. Thus $1-R$ is the mean of
$u/(u+t)$ at the points $t=(m-W+d)/d$ in $(0,1]$ in this sum.
By inclusion--exclusion their cumulative distribution differs
from the uniform one by $O(\tau(d)/\ph(d))$. For $d\to\infty$
this is $o(1)$, since $\tau(d)\le2\sqrt d$ and
$d/\ph(d)\ll\log\log(3d)$. The integrand has variation at most one,
so the mean equals
$\int_0^1 u/(u+t)\dd t+o(1)=G(u)+o(1)$. For bounded $d$ we have
$u\to\infty$, and both quantities tend to one. These cases suffice
for uniformity, since any sequence has a subsequence with $d$ bounded
or $d\to\infty$. This proves \eqref{m0}.

For \eqref{m1}, replacing $w_m$ by $1/m$ costs at most $VR\le V$.
Partial summation of the harmonic series gives, uniformly for $y\ge1$,
\[
 \sum_{j\le y}\frac{\log(y/j)}j
       =\tfrac12\log^2 y+\gamma\log y+O(1).
\]
Consequently the modified sum equals
\[
 \rho_d\sum_{e\mid d}\frac{\mu(e)}e
       \left(\tfrac12(V-\log e)^2+\gamma(V-\log e)+O(1)\right).
\]
The leading term is $V^2/2$. To bound the rest use
\[
 \sum_{e\mid d}\frac{|\mu(e)|}e\le \rho_d,\qquad
 \sum_{e\mid d}\frac{|\mu(e)|\log e}e
 \le \rho_d\sum_{q\mid d}\frac{\log q}{q+1}\le \rho_d\D(d).
\]
Since $\log^2 e\le V\log e$, the remaining terms are
$O(V\rho_d^2(1+\D(d)))=o(V^2)$.
\end{proof}

\subsection{Prime counts in the cofactor intervals}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
We use the classical prime number theorem in arithmetic progressions
with a possible exceptional term
\cite[Corollary~11.20, (11.33) and (11.35)]{MV}.
For absolute $b,c>0$, $d\le\exp(b\sqrt{\log x})$ and $(r,d)=1$,
\begin{equation}\label{pnt}
 \pi(x;d,r)=\frac1{\ph(d)}
       \int_2^x\frac{1-\chi(r)t^{-\Delta}}{\log t}\dd t
     +O\big(x\exp(-c\sqrt{\log x})\big).
\end{equation}
Here $\pi(x;d,r)$ counts primes up to $x$ in class $r$. The character
term is omitted unless a real nonprincipal character modulo $d$ has
a real zero $\beta=1-\Delta$ with $0<\Delta<c_0/\log(2d)$.
Choose $c_0>0$ sufficiently small and absolute, so that $\beta>1/2$
and the classical zero-free region with at most one exception for
the characters modulo $d$ gives uniqueness. We use this same choice
for every endpoint. Reducing the threshold only discards terms with
$x^{-\Delta}\le\exp(-c'\sqrt{\log x})$ in the stated range.
The substitution $u=t^\beta$ in the exceptional logarithmic
integral gives the second integrand in \eqref{pnt}. We may take
$\beta\ge3/4$, so the change of lower limit costs $O(1)$.

Choose $2a<b$ and $4a<c$. Sum \eqref{pnt} over the two ends of
$I_m$ and multiply by $L/k$. All endpoints are between $k$ and
$kW$, so the error including rounding is
$O(LW^2\exp(-c\sqrt L)+LW/k)=o(1)$.
For $V=o(\sqrt L)$ the exceptional contribution is $o(1)$ by
Appendix~\ref{app:exc}. For the larger range we invoke \eqref{zf}.
If $\chi^*$ is the primitive character inducing $\chi$, its conductor
$f$ divides $d$. The extra Euler factors do not vanish at $\beta$,
so $\LL(\beta,\chi^*)=0$. Thus $t^{-\Delta}\le\exp(-c_1\sqrt L)$
on all intervals for an absolute $c_1>0$. The normalized exceptional
contribution is $O(S_0\exp(-c_1\sqrt L))=o(1)$.

For the ordinary integral, put $v=\log(t/k)$. Then
\[
            \frac L{\log t}=1-\frac vL+O(V^2/L^2).
\]
On any nonempty $I_m$ the mean of $v$ differs from $\log(W/m)$ by
at most one. Indeed, after scaling by the upper endpoint this
difference in absolute value is the mean of $-\log y$ on a terminal
subinterval of $(0,1]$. Since $|I_m|=kdw_m$ we obtain
\[
 \frac{LC}{k}=S_0-\frac{S_1}{L}
             +O(S_0/L+S_0V^2/L^2)+o(1).
\]
Lemma~\ref{mom} and $V=O(\sqrt L)$ give \eqref{expansion}.
\end{proof}

\section{Near minimizers and prescribed excess}\label{sec:excess}

\begin{proof}[Proof of Theorem~\ref{th:stability}]
Choose $d$ to be the least prime at least $Z$, and put $n=d+1$.
Then $M=kd+1\ge kZ$. By the prime number theorem $d/Z\to1$,
so this progression is admissible in every domain for large $k$.
Also $W/Z\to1$, $\D(d)\to0$ and $u\to0$. Proposition~\ref{prop:local}
gives the upper bound in \eqref{minimum}.

It suffices for the lower bound and necessity to consider sequences
with $LC/k\le\log Z+O(1)$. By Lemma~\ref{loc}, $M=O(kZ)$. Hence
$Z\le W=O(Z)$, and $V=\log Z+O(1)$. Thus $V=o(\sqrt L)$ in
the first range and $V\le2a\sqrt L$ eventually in the second.
In either case $V^2/L-(\log Z)^2/L=o(1)$. Thus for every sequence
with $M\ge kZ$ and $W=O(Z)$, Proposition~\ref{prop:local} gives
\begin{equation}\label{excess}
 \frac{LC}{k}-\left(\log Z+\gamma-1-\frac{(\log Z)^2}{2L}\right)
     =\log(W/Z)+\D(d)+G(u)+o(1).
\end{equation}
The three contributions measure, respectively, the excess height,
the effect of the prime divisors of $d$ and the displacement of
the first term. All are nonnegative, proving \eqref{minimum}. The function $G$ is strictly increasing from 0 to
the limit 1, as is clear from its integral representation. Since
$W=d(1+u)$, vanishing of all three terms is equivalent to
\eqref{stability}. Conversely \eqref{stability} itself gives
$W/Z\to1$, so \eqref{excess} applies and proves sufficiency.

For $\lambda=0$ use the prime choice above. For fixed $\lambda>0$
put $x=\sqrt{\log Z}$ and
\[
                  m=\prod_{x<q\le e^\lambda x}q .
\]
The prime number theorem gives $\log m=O_\lambda(x)=o(\log Z)$ and,
by partial summation, $\D(m)=\lambda+o(1)$. Let $r$ be the first
prime at least $Z/m$ and take $d=mr$, $n=d+1$. Then $r>e^\lambda x$
eventually, $d\ge Z$, $d/Z\to1$ and $\D(d)=\lambda+o(1)$. Every
prime factor of $d$ exceeds $x$, and \eqref{excess} gives the asserted
limit.
\end{proof}

\section{An extension assuming \texorpdfstring{$abc$}{abc}}

Under $abc$, Granville's argument in Laishram and
Shorey~\cite[Section~6]{LS15} bounds the length
of a progression whose product is a perfect power. We ask how many
positions have a prime of valuation one above $k$. We retain the
hypothesis explicitly in view of the recent preprint~\cite{OAIabc}.
We use the ordinary
$abc$ inequality, namely $c\ll_\eps \operatorname{rad}(abc)^{1+\eps}$
for coprime positive integers $a+b=c$ and each $\eps>0$. Here
$\operatorname{rad}(m)$ is the product of the distinct primes in $m$.

The density inequality below also follows from the estimates of
Pineda Montoya~\cite[Theorem~5.4, (5.1)--(5.3)]{PM} for radicals
on blocks of fixed length. We include the argument to show how the dependence on $M$
allows us to remove the height restriction in the two extremal
theorems.

\begin{proposition}\label{abc}
Assume the $abc$ inequality. Uniformly in coprime positive $n,d$,
as $k\to\infty$,
\[
                  \frac{s_1}{k}\ge1-\frac{\log k}{\log M}-o(1).
\]
In particular Theorems~\ref{th:race} and~\ref{th:stability} hold for
$s_1$ and $b_{\PP}$ with no upper bound on $M,d$ or the size of the
nonempty set $\PP$ of primes. Here one may use the range for $Z$ in (IV),
with the same analytic input at the boundary.
\end{proposition}

\begin{proof}
Fix an integer $h\ge4$. Divide the progression into disjoint blocks
of $h$ consecutive terms and a final remainder. Apply the binary form
estimate of Granville~\cite[Theorem~5]{Gabc} with $\eps=1$
to $\prod_{j=0}^{h-1}(X+jY)$ at $(T_i,d)$ for each block start $i$.
Its linear factors are distinct and $(T_i,d)=1$. For
$H_i=\max(T_i,d)$ this gives
\[
   \prod_{j<h}\operatorname{rad}(T_{i+j})
   \ \ge\ \operatorname{rad}\Big(\prod_{j<h}T_{i+j}\Big)
   \ \gg_h\ H_i^{h-3}.
\]
Each term is at most $hH_i$. With $Y=\log M$, the loss
$\sum\log(T_i/\operatorname{rad}(T_i))$ is therefore at most
$3Y+O_h(1)$ per full block and at most $hY$ for the remainder.
In particular
\[
 \frac{1}{kY}\sum_{i<k}\log\frac{T_i}{\operatorname{rad}(T_i)}
 \le\frac3h+O_h(1/Y)+O(h/k).
\]
Since $M\ge k$, let $k\to\infty$ and then $h\to\infty$.
Using $T_i\ge iM/(k-1)$ for $i>0$ we get
$\sum_i\log\operatorname{rad}(T_i)=kY-o(kY)$.

Put $z_i=\log\operatorname{rad}(a_i)$. Each prime $q\le k$ divides
terms in at most one residue class of indices. Mertens' estimate gives
$\sum_i z_i\le\sum_{q\le k}(k/q+1)\log q=kL+O(k)$.
At every index missed by $s_1$, $\operatorname{rad}(R_i)^2\le R_i$.
Consequently
\[
  \operatorname{rad}(T_i)^2
  \le \operatorname{rad}(a_i)\,a_iR_i\le e^{z_i}M ,
\]
so $2\log\operatorname{rad}(T_i)\le Y+z_i$. Use the bound $2Y$ at
the other indices and sum to obtain
\[
                    2kY-o(kY)\le(k+s_1)Y+kL+O(k).
\]
This proves the inequality. For $M\ge k^2$ it gives
$s_1\ge(1/2-o(1))k$, enough for Lemma~\ref{loc}. Below $k^2$ the two
counts agree for every nonempty list, so the remaining proofs apply
unchanged.
\end{proof}

\section{Further questions}

Theorem~\ref{th:main} leaves a finite range of lengths below
$\exp(200\,000)$, with $n$ and $d$ still unbounded. One can see
the cost of our parameters in Section~\ref{sec:inversion}. With
$N=e^{73000}$ and $X=e^{1000}$, to reach the sieve length $X^{51}$
using our lower bound requires
\[
             0.986L-146000-\log10368>51000.
\]
This alone puts $L$ above $199\,806$. Can one choose the three
denominators on a smaller scale?

In Section~\ref{sec:frey} we use many repetitions of a single pattern
to obtain the same trace congruences. Can one combine congruences
from different patterns when each occurs too rarely on its own?

At arbitrary height, can one take \emph{all} prime exponents at
once in Theorem~\ref{th:lists}(a)? More precisely, if $M\ge k^2$,
are there always $\gg k\log L/L$ indices $i$ for which $R_i$ is
not a perfect power?

A prime of valuation one would give more. To see the difference,
consider a rough part counted by $b_{\{2,3\}}$ but missed by $s_1$.
With exactly five prime factors counted with multiplicity, the only
possibilities are
\[
                   q^5\qquad\text{and}\qquad q^2r^3
                   \quad(q,r>k\text{ distinct primes}).
\]
Adding $5$ to the list rules out the first. The second obstructs
every exponent since $\gcd(2,3)=1$, yet neither prime occurs just
once. For $M\le Ak^5$ the smaller prime is at most $A^{1/5}k$.
This is what makes the counting argument in Corollary~\ref{cor:one}
work. At arbitrary height both primes can be much larger, and the
determinant in \eqref{det} requires a common exponent.

If we allow primes just below $k$, Theorem~\ref{th:short} in
Appendix~\ref{app:short} gives $k^{1-o(1)}$ primes of valuation one
when $M\ge k^2$ and $\log M=o(L^{3/2}/\sqrt{\log L})$. They force
$k^{1-o(1)}$ deletions before the product can be powerful, but none
contributes to $s_1$. Proposition~\ref{abc} suggests the following
question about primes above $k$.

Can one prove, without $abc$, that for every fixed $D>0$ there is
a $c_D>0$ such that, for all sufficiently large $k$,
\[
                   s_1\ge c_Dk\qquad(d\le k^D,\ M\ge k^2)\,?
\]

\appendix
\section{The contribution of an exceptional character}\label{app:exc}

Here we complete the proof of Proposition~\ref{prop:local} when
$V=o(\sqrt L)$. Let $\chi$ be the real nonprincipal character
modulo $d$ in \eqref{pnt}, possibly imprimitive, and recall that
$\Delta\log(2d)<c_0$. It remains to bound the normalized exceptional
term. Replacing $L/\log t$ by 1 and
$t^{-\Delta}$ by $\exp(-\Delta L)$ costs $O(S_0V/L)=o(1)$, since
$\Delta\exp(-\Delta L)\le1/(eL)$. As $\chi$ is real, the term left is
\[
       -\chi(n)\exp(-\Delta L) \rho_d\sum_{m\le W}\chi(m)w_m .
\]
For bounded $d$ this tends to zero by the exponential factor.
Suppose $d\to\infty$. The difference $1/m-w_m$ vanishes up to
$W-d$, then increases to at most $1/d$. Partial summation with the
P\'olya--Vinogradov bound $\ll\sqrt d\log(2d)$, valid also for
imprimitive nonprincipal characters~\cite[Theorem~9.18]{MV}, gives, on writing
$\LL(s,\chi)$ for the Dirichlet $L$-function,
\[
 \rho_d\sum_{m\le W}\chi(m)w_m
  =\rho_d\LL(1,\chi)+O\big(\rho_d\sqrt d\log(2d)(1/d+1/W)\big)
  =\rho_d\LL(1,\chi)+o(1).
\]
Here $\rho_d\ll\log\log(3d)$ as in Lemma~\ref{mom}. For $\beta\le\sigma\le1$
we have $\rho_d|\LL'(\sigma,\chi)|\ll\log^2(2d)$. Indeed up to $d^2$
use $m^{1-\sigma}\le\exp(2\Delta\log d)=O(1)$, $\log m\le2\log d$
and \eqref{harm}.
Beyond $d^2$ periodicity and partial summation bound the tail before
multiplication by $\rho_d$ by $O(d^{1-2\sigma}\log d)$. This is
negligible even after multiplication, since $\sigma\ge\beta\ge3/4$
for large $d$.
As $\LL(\beta,\chi)=0$, the exceptional term is
\[
 O\big(\Delta\exp(-\Delta L)\log^2(2d)\big)+o(1)=o(1).
\]
This estimate gives only $O(1)$ when $\log d\asymp\sqrt L$.

\section{Primes just below the length}\label{app:short}

A prime just below $k$ can divide two terms, but then it must
divide one of the first few. We bound the number of such primes
and of those whose square divides a term. The primes left over
force deletions even if the only requirement on the subproduct
is that it be \emph{powerful}, meaning that every prime divisor
occurs to exponent at least two. Since these primes are below
$k$, they do not contribute to the rough parts $R_i$.

\begin{theorem}\label{th:short}
There are absolute constants $C,c>0$ with the following property.
Let $n,d$ be coprime positive integers, $M=n+(k-1)d$, $L=\log k$
and $T=\log L$. Suppose $k^2\le M\le \exp(cL^{3/2}/\sqrt T)$. Put
\[
 t=\left\lceil\frac{\log M}{L}\right\rceil,\qquad
 \lambda=C(t^2T/L)^{1/3},\qquad Y=k^{1-\lambda}.
\]
Then, uniformly as $k\to\infty$,
\[
 \#\left\{q\text{ prime}: k-Y<q<k,\quad
           v_q\left(\prod_{i=0}^{k-1}T_i\right)=1\right\}
      \sim \frac YL .
\]
Every powerful subproduct omits at least $(1-o(1))Y/\log M$
terms. If $\log M=o(L^{3/2}/\sqrt T)$, both the prime count
and this lower bound are $k^{1-o(1)}$.
\end{theorem}

\begin{proof}
Take $C$ sufficiently large as specified below and
$c=(4C)^{-3/2}/2$. Then $2\le t\le 2c\sqrt{L/T}$ and
$\lambda\le1/4$ for large $k$. Write $\mathcal I=(k-Y,k)$,
$Y_1=Y$ and $Y_2=k$. We shall show for $a=1,2$ that
\begin{equation}\label{short:exceptions}
 \#\{q\in\mathcal I\cap\mathbb Z:q^a\mid T_i
       \text{ for some }0\le i<Y_a\}\ll Y/L^3.
\end{equation}
Indeed, take $x=k-Y$ and interval length $Y$. Since
$\lambda L\to\infty$, we have $Y/k\to0$. Also $Y\ge k^{3/4}$, so Huxley's estimate~\cite{Huxley}, in the
form recalled in \cite[p.~83, (1)]{Bazzanella}, gives
$\psi(k)-\psi(k-Y)\sim Y$, where $\psi$ is Chebyshev's function.
Higher prime powers contribute $O(\sqrt k\log^2 k)$, and
$\log q\sim L$ throughout $\mathcal I$. Thus $\mathcal I$ contains
$(1+o(1))Y/L$ primes. At most $O(tL)$ divide $d$. Each other prime
divides some $T_i$, since $k>q$. Two such indices differ by at
least $q$, so the smaller is below $Y$. A single occurrence
of multiplicity greater than one is covered by $a=2$. This gives
the asymptotic. Each prime counted forces omission of its unique
term, and a term supports at most $\log M/\log(k-Y)$ of them.
As $\lambda L\to\infty$, we have $\log(k-Y)=L+o(1)$, giving the
deletion bound. Under the last hypothesis $\lambda=o(1)$.

\subsection*{A relation on a short block}
Fix $a$. For each integer $q$ counted in \eqref{short:exceptions}
choose one such $i$ and put $b=T_i/q^a$. Thus
\[
 q^ab\equiv n\pmod d,\qquad |b-n/q^a|\le E=d\eps_a,\qquad
 \eps_a=4Y_a/k^a\le4k^{-\lambda}.
\]
Set
\[
 R=t/\lambda,\quad J=\lceil4R\rceil,\quad I=J+2t,\qquad
 H=\left\lfloor\exp\left(\frac{\lambda L}{10^4R}\right)\right\rfloor .
\]
Since $R=C^{-1}(tL/T)^{1/3}$ and $\lambda L=C^3R^2T$, we have
$L^{0.3}\le R\le L^{1/2}$ and $\log H\sim C^3RT/10^4$.
In particular $H=k^{o(1)}$ exceeds every fixed power of $L$.
Partition the integers of $\mathcal I$ into blocks of $H$
consecutive integers. The last incomplete block and all blocks
with fewer than $H/L^3$ chosen points contribute $O(Y/L^3)$.

In any remaining block put $x=q-q_0$, where $q_0$ is its first
integer. Form the matrix with one row per chosen point and
$N=I+J+2$ columns
\[
                 1,x,\ldots,x^I,\qquad b,xb,\ldots,x^Jb .
\]
Each minor of order $N$ is divisible by $d^{J-a+1}$. For
$j=J,\ldots,a$ replace $x^jb$ by $x^{j-a}((q_0+x)^ab-n)$.
This adds integral combinations of earlier columns and gives
entries divisible by $d$.

To bound the same minor over $\mathbb R$, subtract from $b$
in the original columns the Taylor polynomial of $n/(q_0+x)^a$
at zero through degree $2t$. The required pure powers are present
since $I=J+2t$. As $q_0\ge k/2$ and $n\le k^t$, the remainder
is $O((t+1)k^{t-a}(2H/k)^{2t+1})=o(k^{-1})$ by Taylor's theorem.
Thus the absolute minor divided by $d^{J-a+1}$ is at most
\[
 N!\, H^{I(I+1)/2+J(J+1)/2}d^a(2\eps_a)^{J+1}.
\]
Its logarithm is at most
$O(R\log R)+50R^2\log H+2tL-\lambda(J+1)L<0$,
since $I,J\le6R$, $50R^2\log H\le0.005tL$ and
$\lambda J\ge4t$. Hence all these minors vanish.

Expressing one dependent column in terms of a basis by Cramer's
rule and clearing the determinant gives
$U_0(x)+V_0(x)b=0$ with integral polynomials of degrees at most
$I,J$. Both are nonzero since $b>0$ and there are more than $I$
points. Their coefficients are $\exp(O(RtL))$ in absolute value,
by the minor expansion and $I\log H=O(tL)$.
Cancel a primitive integral greatest common divisor $G$ to obtain
$U,V$ coprime over $\mathbb Q$. The quotients are integral since
clearing any least denominator greater than one and reducing
modulo a prime dividing it would give a product of two nonzero
polynomials equal to zero. The coefficient bound persists.
Indeed, at $I+1$ integers in $[0,2I]$ avoiding the roots of $G$,
the quotient values are bounded by the original values in modulus.
Lagrange interpolation costs at most $(I+1)(2I+1)^I$ in passing
from values to coefficients. Discard the at most $I$ roots of $G$
in the block and call the other chosen points retained.

\subsection*{Eliminating a nonconstant denominator}
Suppose $s=\deg V\ge1$. There is a nonzero integer $B$ of
logarithmic size $O(R^2tL)\le L^4$ in the ideal $(U,V)$ of
$\mathbb Z[x]$. Indeed, the map $(A,D)\mapsto AU+DV$ with
$\deg A<s$, $\deg D<\deg U$ is injective by coprimality and
square with target the polynomials of degree below $s+\deg U$.
Take its determinant in the monomial bases and apply the
adjugate to $1$. The size bound follows by expansion.
Thus $V(x)\mid B$ at every retained point. Write $W$ for the
primitive part of $V$. Excluding $O(s\sqrt H)$ integers within
$\sqrt H$ of a complex root leaves $|W(x)|\ge H^{s/2}$, whence
\[
               D_x=\prod_{p\mid B}p^{\lceil v_p(W(x))/s\rceil}
                       \ge\sqrt H .
\]
For $e\ge1$, the points with $p^e\mid D_x$ occupy at most $s$
classes modulo $p^e$. Otherwise interpolate $W$ on representatives
of $s+1$ distinct classes. Each value has valuation at least
$s(e-1)+1$, and each Lagrange denominator has valuation at most
$s(e-1)$. All coefficients would be divisible by $p$.

As $B$ has $O(L^4)$ prime factors, those $D_x$ divisible by a prime
above $H^{1/4}$ cost $O(sL^4(H^{3/4}+1))$ points. Each remaining
$D_x$ has a divisor $m\in[H^{1/4},H^{1/2}]$, by multiplying prime
factors until first reaching $H^{1/4}$. For fixed $m$ the Chinese
remainder theorem gives at most $2Hs^{\omega(m)}/m$ points, where
$\omega$ counts distinct prime factors. Multiply this bound by
$m^{1/T}H^{-1/(4T)}\ge1$ and sum over $m$, extending the sum to
all integers supported on primes dividing $B$. The result is
\[
            2H e^{-(\log H)/(4T)}
                  \prod_{p\mid B}\left(1+\frac{s}{p^{1-1/T}-1}\right).
\]
The logarithm of the product is at most $K R$ for an absolute $K$.
For $p\le L^{10}$ we have $(p^{1-1/T}-1)^{-1}\ll1/p$ since
$p^{1/T}\le e^{10}$. Up to $R$, sum $\log(1+O(R)/m)$ over all
integers $1\le m\le R$, obtaining $O(R)$ by integration.
For $R<p\le L^{10}$ the sum of $1/p$ is $O(1)$. Indeed the
primes in $(u,2u]$, $u=2^j$, have product at most
$\binom{2u}u\le4^u$, so contribute $O(1/j)$, and the relevant
$j$ are all comparable to $T$. Larger primes contribute
$O(L^4 R L^{-15/2})$ to the logarithm. Take
$C^3\ge 8\cdot10^4(K+1)$. The displayed bound is then
$O(He^{-R})$, and even with all exclusions we get $o(H/L^3)$
points, a contradiction.

\subsection*{Counting points on the polynomials}
We now have $b=P(q)$ for a rational polynomial of degree
$0\le r\le I$ on at least $H/(2L^3)$ retained points of each
remaining block. Put
\[
 A_r=\exp(20(r+1)^2T),\qquad B_r=2^{10(r+2)},\qquad h=H/L^6 .
\]
Group the retained points in order into batches of $r+a+1$.
There are at least $H/(4(r+3)L^3)$ full batches with total
span below $H$, so one batch spans at most $4(r+3)L^3$.
Its Vandermonde product is at most $A_r$, since each difference
has logarithm at most $4T$ and there are at most $3(r+1)^2$ pairs.
Both $P(q)$ and $(q^aP(q)-n)/d$ take integer values there, so
their coefficient denominators divide this product by interpolation.
In particular $d\le A_r$ from the constant coefficient $-n/d$,
and the leading coefficient $\mu$ of $P$ has $|\mu|\ge A_r^{-1}$.

Require also $C^3\ge10^9$. Uniformly for $0\le r\le6R$ we have
\begin{equation}\label{short:margins}
 \log\big((r+2)B_r^2 A_r^3\big)+6rT
       \le100(r+1)^2T\le\lambda L/10 .
\end{equation}
For $r\ge1$ the middle expression is also at most $r\log H/2$,
since $(r+1)^2\le24rR$. Thus $d\le k^{\lambda/10}$ and
$n=M-(k-1)d\ge k^2/2$ whenever such a block occurs.

Choose $r+2$ retained points including both extremes by spacing
their ranks as evenly as possible. The gaps are at least $h$,
since the number of points is at least $H/(2L^3)$ and $r\le6\sqrt L$.
Write $\Delta$ for their span and put
\[
 F=\frac n{k^{a+r}},\qquad
 g(z)=\binom{a+r-1}r\frac n{z^{a+r}}.
\]
On $[k/2,k]$ we have $F\le g\le B_rF$ and
$F/k\le |g'|\le B_rF/k$. Comparing $P$ with $f(z)=n/z^a$
on the first $r+1$ nodes and then on all $r+2$ gives
\begin{equation}\label{short:differences}
 \big||\mu|-g(\xi)\big|\le(r+1)E h^{-r},\qquad
 \frac Fk\le\frac{2(r+2)E}{\Delta h^r}
\end{equation}
for some $\xi$ in the span. Indeed the degree-$j$ coefficient of
the interpolant of $f$ on $j+1$ nodes equals $f^{(j)}(\xi_j)/j!$
by repeated Rolle's theorem applied to the error. Its modulus
is $g(\xi_r)$ for $j=r$ and at least $F/k$ for $j=r+1$.
For $P$ the corresponding coefficients are $\mu$ and zero.
Changing each value by at most $E$ costs at most $E$ times the
sum of reciprocal absolute Lagrange denominators. Each difference
is at least $h$, and for $j=r+1$ each denominator has one factor
at least $\Delta/2$ from the farther endpoint.

The second bound in \eqref{short:differences} controls the variation
of $g$ over the entire span. Hence at every retained point
\[
 \big||\mu|-g(q)\big|\le4(r+2)B_r E h^{-r}=o(A_r^{-1})
\]
by \eqref{short:margins} and $E\le4A_r k^{-\lambda}$. Thus
$|\mu|\le2B_r F$. Summing the possible positive numerators for
each denominator $m\le A_r$ gives at most
$\sum_{m\le A_r}2B_r Fm\ll B_r F A_r^2$ magnitudes.
For each magnitude, monotonicity and $|g'|\ge F/k$ confine the
retained points of \emph{all} blocks of this degree and magnitude
to one interval of length $O((r+2)B_r kE/(Fh^r))$.
This also bounds the number of integers there, since
\eqref{short:differences} gives $(r+2)kE/(Fh^r)\ge\Delta/2$.
Multiplying and using $d\le A_r$ bounds the total at degree $r$ by
\[
                 O\big((r+2)B_r^2 A_r^3 k\eps_a h^{-r}\big).
\]
For $r\ge1$ this is $O(YH^{-r/2})$ by \eqref{short:margins} and
the bound following it. For $r=0$, $a=2$ it is $O(L^{60})$.
For $r=0$, $a=1$ we have $F/k=n/k^2\ge1/2$, contrary
to \eqref{short:differences} since $E\le4A_0k^{-\lambda}=o(1)$.
Summing over degrees and recalling that at least half the chosen
points in each such block were retained proves
\eqref{short:exceptions}.
\end{proof}

\section*{AI statement}
OpenAI's GPT-6 assisted with developing the proofs, checking the
arguments and revising the exposition. The author takes full
responsibility for all mathematical results and the contents of this
manuscript.

\end{document}